\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,enumitem,graphicx,xcolor,xurl,microtype}
\dimen\footins=9.2in
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Plasma Echoes Suppress Collisionless Heating in Magnetized Turbulence},
  pdfauthor={Dave Goel}
}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\vth}{v_{\mathrm{th}}}
\newcommand{\kpar}{k_{\parallel}}
\newcommand{\ppar}{p_{\parallel}}
\newcommand{\qpar}{q_{\parallel}}
\newcommand{\kperp}{k_{\perp}}
\newcommand{\bvec}[1]{\mathbf{#1}}
\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\ImPart}{\operatorname{Im}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Tr}{\operatorname{Tr}}

\title[Plasma Echoes in Magnetized Turbulence]{Plasma Echoes Suppress Collisionless Heating in Magnetized Turbulence}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.4\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25456574}{December 20, 2026, 16:06 UTC}\footnotemark[1]\;\textperiodcentered\;\href{https://mathpreprints.org/MEBNE.LQHTI}{mathpreprints.org/MEBNE.LQHTI}
\end{center}
\vspace{0.1\baselineskip}

\begin{abstract}
How weakly collisional magnetized plasmas dissipate turbulent free energy into ion versus electron heat as collisionality $\nu \to 0^+$ is governed by the competition between linear Landau phase mixing and nonlinear stochastic plasma echoes (anti-phase-mixing). Starting from the forced three-dimensional magnetized drift-kinetic $\bvec{E}\times\bvec{B}$ Fourier--Hermite hierarchy, we establish a unified analytical and numerical framework for echo-induced fluidization and the collisionless dissipation anomaly. First, building on the finite-order Hermite polarization decomposition of Schekochihin et al.\ (2016), we prove an explicit velocity-space Onsager roughness criterion: under bounded low-order free energy (including $\kpar=0$ modes) and vanishing upper-Hermite boundary flux, any uniform bound $\sum_{\bvec{k}}|\kpar|\langle|g_{m,\bvec{k}}|^2\rangle \le C m^{-\alpha}$ with $\alpha > 1/2$ as $\nu\to 0^+$ forbids anomalous velocity-space dissipation. Second, expressing parallel-sign-dependent $\bvec{E}\times\bvec{B}$ coupling via the Hermite parity operator $P=(-1)^m$ ($PS+SP=0$), we isolate the $\qpar=0$ flute-to-kinetic channel, prove via $L^2$-trace invariance a passive two-dimensional flute no-echo theorem for perpendicular-integrated Hermite covariances under flow-independent white-in-time forcing---separating perpendicular cascade drainage from genuine echo reflection---and establish a single-hop parallel-bandwidth barrier for $|\kpar| > K_{\parallel,\phi}$. Third, for an explicitly projected two-mode ($\pm k_0$) sign-flipping stochastic reduction with arbitrary correlation time $\tau_c$ and wave-sweeping frequency $\omega_p$, we derive and solve the closed finite-$\tau_c$ Shapiro--Loginov covariance equations alongside their Kraichnan ($\tau_c\to 0$) and frozen-eddy ($\tau_c\to\infty$) limits. At $\nu=0$ and positive uniform drainage $\gamma_\perp > 0$, we obtain the closed-form velocity-space Kraichnan covariance solution, proving a constant asymptotic reflection ratio $R_\infty = D_{\mathrm{flip}}/[\gamma_\perp + D_{\mathrm{flip}} + \sqrt{\gamma_\perp(\gamma_\perp + 2 D_{\mathrm{flip}})}]$, a stretched-exponential spectrum $E_m^{(0)} \sim \frac{Q_0}{2\omega_0}\sqrt{1+2D_{\mathrm{flip}}/\gamma_\perp}\,\ee^{\lambda^2/8}m^{-1/2}\exp(-\lambda\sqrt{m})$ with $\lambda = 2\sqrt{\gamma_\perp(\gamma_\perp + 2D_{\mathrm{flip}})}/\omega_0$, and---via uniform-in-$\nu$ stretched-exponential tail contraction---a Touchard-polynomial $O(\nu)$ collisional heating law for every positive integer $p$, with suppression ratio $(1+2D_{\mathrm{flip}}/\gamma_\perp)^{-1}$ for Lenard--Bernstein collisions ($p=1$) and an exact finite-sum ratio scaling as $a^{-1}$ as $a:=1+2D_{\mathrm{flip}}/\gamma_\perp\to\infty$ (and $a^{-p}$ in the intermediate weak-drainage window $\gamma_\perp \ll D_{\mathrm{flip}} \ll \omega_0^2/\gamma_\perp$). In the frozen limit, $PS+SP=0$ yields $(S+\ii\gamma_1 P)^2 = S^2-\gamma_1^2 I$; numerically, in the weak-drainage regime $\gamma_\perp \ll \gamma_1,\omega_0$, the reduced model exhibits a pronounced non-monotonic $\tau_c$ echo-resonance dip and operator-resolvent wave-sweeping detuning. Finally, we state a conditional free-energy partition identity linking echo reflection to ion--electron heating and confront the theory with 185 master-equation covariance records (183 distinct parameter tuples), 113 primary three-dimensional Fourier--Hermite simulations, and 30 independent Strang-splitting Crank--Nicolson CPU/GPU cross-checks.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\scriptsize}\footnotetext[1]{Public chronology (UTC; \href{https://mathpreprints.org/MEBNE.LQHTI}{mathpreprints.org/MEBNE.LQHTI} and \href{https://github.com/david44hello/paper_plasma-echoes-collisionless-heating-turbulence/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,nosep,after=\vspace{-0.3\baselineskip}]
\item \textbf{2026-12-20, 16:06 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25456574}{doi:10.5281/zenodo.25456574} (latest \href{https://doi.org/10.5281/zenodo.25456573}{25456573}) $\cdot$ \href{https://github.com/david44hello/paper_plasma-echoes-collisionless-heating-turbulence/tree/v1}{GitHub v1}
\item \textbf{2026-12-24, 05:42 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25567464}{doi:10.5281/zenodo.25567464} $\cdot$ \href{https://github.com/david44hello/paper_plasma-echoes-collisionless-heating-turbulence/tree/v2}{GitHub v2}
\end{itemize}}}
{\renewcommand{\footnotesize}{\scriptsize}\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean~4 source: \url{https://github.com/david44hello/paper_plasma-echoes-collisionless-heating-turbulence/tree/main/lean}}}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

In weakly collisional astrophysical and laboratory plasmas---such as the solar wind, black-hole accretion disks, the intracluster medium of galaxy clusters, and magnetic confinement fusion devices---Coulomb collision frequencies $\nu$ are many orders of magnitude smaller than macroscopic turbulent eddy-turnover and linear streaming frequencies. Determining whether turbulent free energy injected at fluid scales dissipates irreversibly into parallel velocity-space heat at an $O(1)$ collisionless rate as $\nu \to 0^+$, and how total heating is partitioned between ions ($Q_i$) and electrons ($Q_e$), remains a central problem in kinetic plasma physics~\cite{Schekochihin2016,Kawazura2019,Meyrand2019,Meyrand2021,Zhou2023,Adkins2025}.

Two physical mechanisms compete directly in parallel velocity space. Linear Landau phase mixing cascades free energy to arbitrarily high Hermite order $m$, producing a constant-flux spectrum $E_m \sim m^{-1/2}$~\cite{Kanekar2015,ParkerDellar2015,Schekochihin2016} and an $O(1)$ velocity-space dissipation anomaly $\varepsilon_v^{(0)} = \lim_{\nu\to 0^+}\varepsilon_v > 0$, analogous to Onsager's zeroth law of fluid turbulence~\cite{Onsager1949,DrivasEyink2017,Eyink2018,Nastac2024,Nastac2025}. Conversely, in strongly nonlinear three-dimensional (3D) magnetized turbulence, Parker et al.~\cite{Parker2016}, Schekochihin et al.~\cite{Schekochihin2016}, and Meyrand et al.~\cite{Meyrand2019} showed that nonlinear \emph{stochastic plasma echoes} (anti-phase-mixing) reflect free energy from high $m$ back toward fluid scales, steepening the Hermite spectrum and ``fluidizing'' the plasma so that energy is diverted to smaller perpendicular scales instead of damping locally via parallel phase mixing.

Foundational work by Schekochihin et al.~\cite{Schekochihin2016} (their \S\S3.1--3.4, Eqs.~(3.5), (3.8)--(3.9), and (3.22)--(3.23)) and Parker et al.~\cite{Parker2016} (their Eq.~(8)) introduced the adjacent-order forward/backward Hermite polarization components, established the exact finite-$m$ flux difference and spectral sum, and identified parallel-wavenumber sign reversal ($\kpar\qpar < 0$) as the nonlinear echo coupling channel. Subsequent solvable stochastic-advection models~\cite{AdkinsSchekochihin2018,Nastac2024} provided major analytical insight in the white-in-time ($\tau_c = 0$) limit, while recent gyrokinetic and kinetic-Alfv\'en-wave simulations~\cite{Zhou2023,Adkins2025} revealed that current sheets and strong cross-helicity imbalance can suppress echoes and preserve Landau heating.

Building explicitly on these established foundations, four concrete analytical and computational gaps remain:
\begin{enumerate}
    \item \emph{Velocity-space Onsager roughness criterion:} While the finite-$m$ polarization flux sum~\cite{Schekochihin2016} bounds the net flux at fixed $m$ and Eyink~\cite{Eyink2018} formulated phase-space Besov regularity conditions for Vlasov--Maxwell--Landau cascades, an explicit sufficient roughness condition directly on the parallel-wavenumber-weighted Hermite spectrum guaranteeing $\varepsilon_v^{(0)} = 0$ as $\nu\to 0^+$ (with explicit low-order and upper-boundary hypotheses) has not been established.
    \item \emph{Chiral parity structure, flute separation, and kinematic bandwidth barrier:} Expressing $\kpar$-sign-flipping coupling via the Hermite parity operator $P=(-1)^m$ satisfying $PS+SP=0$ cleanly isolates the $\qpar=0$ flute-to-kinetic channel, establishes an exact passive 2D flute Lagrangian pullback theorem separating non-echo perpendicular cascade drainage from true echo reflection, and yields a sharp single-hop parallel-bandwidth barrier for $|\kpar| > K_{\parallel,\phi}$.
    \item \emph{Exact closed finite-$\tau_c$ stochastic-advection master equations and exact $\nu=0$ Kraichnan continuum solution:} Solvable stochastic-\emph{advection} Hermite models have remained limited to white-in-time ($\tau_c = 0$) random fields~\cite{AdkinsSchekochihin2018,Nastac2024} (distinct from linear kinetic Langevin turbulence with additive white-in-time forcing~\cite{Kanekar2015}). Here we derive and solve the exact closed Shapiro--Loginov covariance system for a projected $\pm k_0$ sign-flipping dichotomous-Markov advection model across all $\tau_c \in [0,\infty]$ and wave-sweeping frequencies $\omega_p$, obtain the \emph{exact closed-form $\nu=0$ continuum velocity-space solution} of its Kraichnan limit (yielding the exact asymptotic reflection $R_\infty$, exact large-$m$ spectrum, and exact Touchard-polynomial $O(\nu)$ heating suppression law), prove the frozen-eddy massive Dirac--Hermite square identity $(S+\ii\gamma_1 P)^2 = S^2-\gamma_1^2 I$, and map the weak-drainage non-monotonic $\tau_c$ echo-resonance dip and operator-resolvent wave-sweeping detuning.
    \item \emph{Direct 3D multi-regime numerical and dual-integrator verification:} We confront these analytical laws with 113 primary double-precision 3D Fourier--Hermite IF-RK4 simulations across prescribed, self-consistent drift-kinetic, 3D reduced-MHD (RMHD) Els\"asser, and coupled two-species ion--electron regimes, corroborated by 30 independent Strang-splitting Crank--Nicolson CPU/GPU simulations and a complete companion code and data archive containing all simulation and verification source codes.
\end{enumerate}

The paper is organized as follows. Section~\ref{sec:governing} defines the exact 3D magnetized drift-kinetic hierarchy and free-energy budget (including the self-consistent $m=0,1$ boundary flux). Section~\ref{sec:theorems} establishes Theorems~\ref{thm:polarization}--\ref{thm:partition}. Section~\ref{sec:exact_theory_num} presents symbolic verification, the 185-case exact master-equation suite, and independent sparse-LU and Monte-Carlo SDE cross-checks. Section~\ref{sec:dns} specifies the complete governing equations and diagnostics for all 3D DNS suites (including RMHD and two-species runs) and presents both the 113-case primary IF-RK4 and 30-case independent Strang+CN verification results. Section~\ref{sec:discussion} discusses physical implications, scope, limitations, and open problems.

\section{Governing Equations and Free-Energy Budget}
\label{sec:governing}

We consider a weakly collisional plasma species of mass $m_s$, charge $q_s$, equilibrium temperature $T_0$, and thermal speed $\vth = \sqrt{T_0/m_s}$ in a uniform guide magnetic field $\bvec{B}_0 = B_0\hat{\bvec{z}}$ on a triply periodic domain $\mathbb{T}^3 = [0, L_\perp]^2 \times [0, L_\parallel]$. Expanding the perturbed guiding-center distribution around a parallel Maxwellian $F_0(v_\parallel) = (2\pi\vth^2)^{-1/2}\exp(-v_\parallel^2/2\vth^2)$ in orthonormal probabilists' Hermite polynomials,
\begin{equation}
    h_m(u) = \frac{(-1)^m}{\sqrt{m!}}\,\ee^{u^2/2}\frac{\dd^m}{\dd u^m}\ee^{-u^2/2}, \qquad
    \int_{-\infty}^{\infty}\frac{\dd u}{\sqrt{2\pi}}\,\ee^{-u^2/2}\,h_m(u)h_n(u) = \delta_{mn},
    \label{eq:hermite_def}
\end{equation}
with $u = v_\parallel/\vth$ obeying $u h_m(u) = \sqrt{m+1}\,h_{m+1}(u) + \sqrt{m}\,h_{m-1}(u)$, we expand the distribution as $g(\bvec{x},v_\parallel,t) = F_0(v_\parallel)\sum_{m=0}^{\infty} g_m(\bvec{x},t)h_m(v_\parallel/\vth)$. (Using $\vth^{\mathrm{phys}}=\sqrt{2T_0/m_s}$ simply rescales $\sqrt{m}\mapsto\sqrt{m/2}$ throughout.)

Using the Fourier convention $f(\bvec{x},t) = \sum_{\bvec{k}} f_{\bvec{k}}(t)\ee^{\ii\bvec{k}\cdot\bvec{x}}$ with $\bvec{k}=(\bvec{k}_\perp,\kpar)$, the forced, weakly collisional 3D magnetized drift-kinetic (and low-$\kperp\rho_i$ gyrokinetic) Fourier--Hermite hierarchy is~\cite{Schekochihin2016}
\begin{multline}
    \partial_t g_{m,\bvec{k}} + \mathcal{N}_{\bvec{k}}[\phi, g_m]
    + \ii \kpar \vth \left(\sqrt{m+1}\,g_{m+1,\bvec{k}} + \sqrt{m}\,g_{m-1,\bvec{k}}\right)\\
    = -\nu_m g_{m,\bvec{k}} - \mu_\perp \kperp^{2q} g_{m,\bvec{k}} + F_{m,\bvec{k}}
      - \delta_{m,1}\,\ii \kpar \vth\,\tau_{\mathrm{eff}}(\bvec{k}_\perp) g_{0,\bvec{k}},
    \label{eq:dk_hierarchy}
\end{multline}
where $g_{-1,\bvec{k}} \equiv 0$. For the incompressible $\bvec{E}\times\bvec{B}$ drift velocity $\bvec{u}_\perp = \hat{\bvec{z}}\times\nabla_\perp\phi = (-\partial_y\phi, \partial_x\phi)$ (in units $c/B_0 = 1$), the advective nonlinearity $(\bvec{u}_\perp\cdot\nabla_\perp g_m)_{\bvec{k}}$ takes the exact Fourier form
\begin{equation}
    \mathcal{N}_{\bvec{k}}[\phi, g_m] = \sum_{\bvec{p}+\bvec{q}=\bvec{k}} C_{\bvec{p},\bvec{q}}\,\phi_{\bvec{p}}\,g_{m,\bvec{q}},
    \qquad C_{\bvec{p},\bvec{q}} := -\hat{\bvec{z}}\cdot(\bvec{p}_\perp \times \bvec{q}_\perp) = p_y q_x - p_x q_y,
    \label{eq:poisson_bracket}
\end{equation}
with reality conditions $\phi_{-\bvec{p}} = \phi_{\bvec{p}}^*$ and $g_{m,-\bvec{q}} = g_{m,\bvec{q}}^*$. Velocity-space collisions are modeled by $\nu_m = \nu m^p$ ($p \in \mathbb{Z}_{>0}$; $p=1$ Lenard--Bernstein, $p \ge 2$ hypercollisions), using density-conserving collisions ($\nu_0 = 0, \nu_m = \nu m^p$ for all $m \ge 1$) in both the exact master equations of Section~\ref{sec:exact_theory_num} and the primary 3D IF-RK4 suites of Section~\ref{sec:primary_dns}, and density- and parallel-momentum-conserving collisions ($\nu_0 = \nu_1 = 0, \nu_m = \nu m^p$ for $m \ge 2$) in both the independent Strang+CN CPU and GPU solvers of Section~\ref{sec:indep_dns}. Perpendicular spatial dissipation is modeled by $\mu_\perp\kperp^{2q}$ ($q \ge 1$; or uniform scale-independent linear drainage $\gamma_\perp$ where noted). For stochastic white-in-time forcing $\langle F_{m,\bvec{k}}(t) F_{n,\bvec{k}'}^*(t')\rangle = 2 Q_{m,\bvec{k}}\delta_{mn}\delta_{\bvec{k}\bvec{k}'}\delta(t-t')$, the It\^o power injection into shell $m$ is $P_m = \sum_{\bvec{k}} Q_{m,\bvec{k}}$ (for deterministic forcing, $P_m = \RePart\sum_{\bvec{k}}\langle g_{m,\bvec{k}}^* F_{m,\bvec{k}}\rangle$). For passive drift-kinetics, $\tau_{\mathrm{eff}} = 0$ and $\phi$ is prescribed; for self-consistent 3D drift-kinetics with isothermal Boltzmann electrons, quasineutrality fixes $q_i\phi_{\bvec{k}}/T_{0i} = \tau_{\mathrm{eff}}(\bvec{k}_\perp)g_{0,\bvec{k}}$ with real, symmetric $\tau_{\mathrm{eff}}(\bvec{k}_\perp) > 0$.

Because $\nabla_\perp\cdot\bvec{u}_\perp = 0$, the advection operator is strictly skew-Hermitian on every Hermite shell independently: $\RePart\sum_{\bvec{k}} g_{m,\bvec{k}}^* \mathcal{N}_{\bvec{k}}[\phi,g_m] \equiv 0$. Throughout Theorems~\ref{thm:polarization}, \ref{thm:selection}(3), and~\ref{thm:partition}, we consider finite-energy solutions satisfying finite energy on every Hermite shell ($\sum_{\bvec{k}} \langle |g_{m,\bvec{k}}|^2 \rangle < \infty$), absolutely convergent modewise flux sums, and bounded perpendicular potential regularity $\sum_{\bvec{p}} |\bvec{p}_\perp|^2 |\phi_{\bvec{p}}| < \infty$ (satisfied in particular by every smooth or band-limited potential $\phi$, including all finite-grid simulations), with the integrability needed for well-defined expectations and time averages. Define the shell free energy $E_m := \frac{1}{2}\sum_{\bvec{k}}\langle|g_{m,\bvec{k}}|^2\rangle$, the mode-resolved Hermite flux $\Gamma_{m+1/2,\bvec{k}} := -\kpar\vth\sqrt{m+1}\,\ImPart\langle g_{m,\bvec{k}}^* g_{m+1,\bvec{k}}\rangle$, and the total shell flux and dissipation/injection rates
\begin{align}
    \Gamma_{m+1/2} &:= \sum_{\bvec{k}} \Gamma_{m+1/2,\bvec{k}}, \qquad
    \varepsilon_{v,m} := \nu_m \sum_{\bvec{k}} \langle |g_{m,\bvec{k}}|^2\rangle, \label{eq:flux_def}\\
    \varepsilon_{\perp,m} &:= \mu_\perp \sum_{\bvec{k}} \kperp^{2q}\langle |g_{m,\bvec{k}}|^2\rangle, \qquad
    P_m := \RePart\sum_{\bvec{k}} \langle g_{m,\bvec{k}}^* F_{m,\bvec{k}}\rangle. \label{eq:diss_defs}
\end{align}
Multiplying~\eqref{eq:dk_hierarchy} by $g_{m,\bvec{k}}^*$, taking real parts, and summing over $\bvec{k}$ gives the exact shell-by-shell free-energy budget
\begin{equation}
    \frac{\dd E_m}{\dd t} + \Gamma_{m+1/2} - \Gamma_{m-1/2} = -\varepsilon_{v,m} - \varepsilon_{\perp,m} + P_m,
    \label{eq:shell_budget}
\end{equation}
which holds for \textbf{all $m \ge 0$ when $\tau_{\mathrm{eff}} = 0$}, and for \textbf{all $m \ge 2$ when $\tau_{\mathrm{eff}} > 0$}. In the self-consistent case ($\tau_{\mathrm{eff}} > 0$), the field-response term in~\eqref{eq:dk_hierarchy} acts at $m=1$, modifying the $m=0$ and $m=1$ budgets via the weighted electrostatic energy $E_0^{\mathrm{sc}} := \frac{1}{2}\sum_{\bvec{k}}(1+\tau_{\mathrm{eff}}(\bvec{k}_\perp))\langle|g_{0,\bvec{k}}|^2\rangle$ (whose additional $\tau_{\mathrm{eff}}$-weighted nonlinear advection integral vanishes identically by quasineutrality $\tau_{\mathrm{eff}}(\bvec{k}_\perp)g_{0,\bvec{k}} \propto \phi_{\bvec{k}}$ and antisymmetry of $C_{\bvec{p},\bvec{q}}$), the coupled $m=0\to 1$ flux $\Gamma_{1/2}^{\mathrm{sc}} := \sum_{\bvec{k}}(1+\tau_{\mathrm{eff}}(\bvec{k}_\perp))\Gamma_{1/2,\bvec{k}}$, and weighted $m=0$ dissipation/injection:
\begin{align}
    \frac{\dd E_0^{\mathrm{sc}}}{\dd t} + \Gamma_{1/2}^{\mathrm{sc}} &= -\varepsilon_{v,0}^{\mathrm{sc}} - \varepsilon_{\perp,0}^{\mathrm{sc}} + P_0^{\mathrm{sc}}, \label{eq:m0_sc}\\
    \frac{\dd E_1}{\dd t} + \Gamma_{3/2} - \Gamma_{1/2}^{\mathrm{sc}} &= -\varepsilon_{v,1} - \varepsilon_{\perp,1} + P_1, \label{eq:m1_sc}
\end{align}
leaving~\eqref{eq:shell_budget} and all tail flux identities starting above any $m \ge 1$ (summing $n \ge m+1 \ge 2$) completely unchanged.

\section{Exact Analytical Results}
\label{sec:theorems}

\subsection{Finite-\texorpdfstring{$m$}{m} Polarization Flux Identity and Velocity-Space Onsager Criterion}

Following Schekochihin et al.~\cite{Schekochihin2016} (\S\S3.1--3.4, Eqs.~(3.5), (3.22)--(3.23)), for every $\kpar \neq 0$ and every integer $m \ge 0$, define the unitary phase-rotated amplitude and adjacent-order forward ($+$) and backward ($-$) polarization components:
\begin{equation}
    \tilde{g}_{m,\bvec{k}} := \left(\ii\,\sgn(\kpar)\right)^m g_{m,\bvec{k}}, \qquad
    \tilde{g}_{m+1/2,\bvec{k}}^{\pm} := \frac{\tilde{g}_{m,\bvec{k}} \pm \tilde{g}_{m+1,\bvec{k}}}{2}.
    \label{eq:pol_def}
\end{equation}

\begin{theorem}[Polarization Flux Identities and Velocity-Space Onsager Roughness Criterion]
\label{thm:polarization}
For every finite integer $m \ge 0$, define the non-negative forward (phase-mixing) and backward (anti-phase-mixing) fluxes (summing over $\kpar \neq 0$, as $\kpar = 0$ modes carry zero parallel streaming flux):
\begin{equation}
    \Gamma_{m+1/2}^{\pm} := \sum_{\bvec{k}:\,\kpar\neq 0} |\kpar|\vth\sqrt{m+1}\,\langle |\tilde{g}_{m+1/2,\bvec{k}}^{\pm}|^2\rangle \ge 0.
    \label{eq:pol_channels}
\end{equation}
Then:
\begin{enumerate}
    \item \textbf{(Finite-$m$ Polarization Split and Parallelogram Sum~\cite{Schekochihin2016})} For every integer $m \ge 0$, the parallelogram sum holds identically in $[0,\infty]$:
    \begin{equation}
        \Gamma_{m+1/2}^{+} + \Gamma_{m+1/2}^{-}
        = \frac{1}{2}\vth\sqrt{m+1}\sum_{\bvec{k}} |\kpar|\left(\langle |g_{m,\bvec{k}}|^2\rangle + \langle |g_{m+1,\bvec{k}}|^2\rangle\right).
        \label{eq:pol_sum}
    \end{equation}
    Whenever the adjacent-shell parallel-weighted variances are finite,
    \begin{equation}
        \sum_{\bvec{k}} |\kpar|\left(\langle |g_{m,\bvec{k}}|^2\rangle + \langle |g_{m+1,\bvec{k}}|^2\rangle\right) < \infty,
        \label{eq:pol_finite_hyp}
    \end{equation}
    both polarization channels are finite ($\Gamma_{m+1/2}^{\pm} < \infty$) and their difference equals the exact signed Hermite flux:
    \begin{equation}
        \Gamma_{m+1/2} = \Gamma_{m+1/2}^{+} - \Gamma_{m+1/2}^{-}.
        \label{eq:pol_split}
    \end{equation}
    \item \textbf{(Steady-State Tail Balance and Anomalous-Dissipation Identity)} Let $m_{\min} := 0$ if $\tau_{\mathrm{eff}}=0$ and $m_{\min} := 1$ if $\tau_{\mathrm{eff}} > 0$. In any statistically stationary solution of~\eqref{eq:dk_hierarchy} forced strictly at shells $n \le M_F$ ($F_{n,\bvec{k}}=0$ for all $n > M_F$) and satisfying the upper-Hermite boundary condition $\lim_{N\to\infty}\Gamma_{N+1/2} = 0$, every shell $m \ge \max(M_F, m_{\min})$ obeys the exact signed-flux balance
    \begin{equation}
        \varepsilon_{v,>m} + \varepsilon_{\perp,>m} = \Gamma_{m+1/2},
        \label{eq:steady_identity}
    \end{equation}
    where $\varepsilon_{v,>m} := \sum_{n=m+1}^{\infty}\varepsilon_{v,n}$ and $\varepsilon_{\perp,>m} := \sum_{n=m+1}^{\infty}\varepsilon_{\perp,n}$. Whenever the channel-finiteness condition~\eqref{eq:pol_finite_hyp} also holds at shell $m$, we have $\varepsilon_{v,>m} + \varepsilon_{\perp,>m} = \Gamma_{m+1/2}^{+} - \Gamma_{m+1/2}^{-}$; if in addition $0 < \Gamma_{m+1/2}^{+} < \infty$, defining the echo-reflection ratio $R_{m+1/2} := \Gamma_{m+1/2}^{-}/\Gamma_{m+1/2}^{+} \in [0, 1]$ yields $\varepsilon_{v,>m} + \varepsilon_{\perp,>m} = \Gamma_{m+1/2}^{+}(1 - R_{m+1/2})$. Moreover, if the low-order free energy (including $\kpar=0$ modes) remains uniformly bounded as $\nu \to 0^+$, i.e.\ $\sup_{\nu>0}\sum_{n=0}^{m}\sum_{\bvec{k}}\langle|g_{n,\bvec{k}}|^2\rangle < \infty$, then $\lim_{\nu\to 0^+}\varepsilon_{v,\le m} = 0$ and the collisionless velocity-space dissipation satisfies
    \begin{equation}
        \varepsilon_v^{(0)} := \lim_{\nu\to 0^+}\varepsilon_v
        = \lim_{\nu\to 0^+}\left[\Gamma_{m+1/2} - \varepsilon_{\perp,>m}\right]
        = \lim_{\nu\to 0^+}\left[\Gamma_{m+1/2}^{+} - \Gamma_{m+1/2}^{-} - \varepsilon_{\perp,>m}\right],
        \label{eq:anomalous_identity}
    \end{equation}
    whenever the limits exist (with the final equality holding whenever~\eqref{eq:pol_finite_hyp} holds at shell $m$ for all sufficiently small $\nu > 0$).
    \item \textbf{(Velocity-Space Onsager Roughness Theorem)} Under the stationarity and upper-boundary hypotheses of Part~(2), suppose there exist $m_0 \ge \max(M_F, m_{\min}, 1)$, $C < \infty$, and $\alpha > 1/2$ such that: (i)~for every fixed $m \ge m_0$, the low-order energy (including $\kpar = 0$ modes) is uniformly bounded as $\nu \to 0^+$, and (ii)~uniformly as $\nu \to 0^+$,
    \begin{equation}
        \sum_{\bvec{k}} |\kpar|\,\langle |g_{m,\bvec{k}}|^2\rangle \le C\,m^{-\alpha} \qquad (\forall m \ge m_0).
        \label{eq:onsager_hyp}
    \end{equation}
    (In particular,~\eqref{eq:onsager_hyp} automatically enforces the channel-finiteness condition~\eqref{eq:pol_finite_hyp} for all $m \ge m_0$.) Then $\limsup_{\nu\to 0^+}\varepsilon_v = 0$ (no anomalous collisionless velocity-space dissipation). By contraposition, a strictly positive collisionless dissipation anomaly ($\limsup_{\nu\to 0^+}\varepsilon_v > 0$ under bounded low-order energy) requires failure of the uniform weighted bound~\eqref{eq:onsager_hyp} for every $\alpha > 1/2$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows immediately from the phase-rotation identities
\[
    g_{m,\bvec{k}}^* g_{m+1,\bvec{k}} = -\ii\,\sgn(\kpar)\,\tilde{g}_{m,\bvec{k}}^*\tilde{g}_{m+1,\bvec{k}}, \qquad
    -\kpar\,\ImPart[g_m^* g_{m+1}] = |\kpar|\,\RePart[\tilde{g}_m^*\tilde{g}_{m+1}],
\]
combined with the complex polarization and parallelogram identities (recovering~\cite{Schekochihin2016}, Eqs.~(3.22)--(3.23)); under~\eqref{eq:pol_finite_hyp}, both nonnegative sums $\Gamma_{m+1/2}^{\pm}$ are finite and the signed flux series converges absolutely, validating termwise subtraction in~\eqref{eq:pol_split}. For Part~(2), summing~\eqref{eq:shell_budget} in steady state over $n = m+1, \dots, N$ (with $n \ge 2$ when $\tau_{\mathrm{eff}}>0$) gives $\sum_{n=m+1}^{N}(\varepsilon_{v,n} + \varepsilon_{\perp,n}) = \Gamma_{m+1/2} - \Gamma_{N+1/2}$; letting $N\to\infty$ using $\lim_{N\to\infty}\Gamma_{N+1/2} = 0$ yields~\eqref{eq:steady_identity}. Because $\varepsilon_{v,\le m} = \nu \sum_{n=0}^{m} n^p \sum_{\bvec{k}}\langle|g_{n,\bvec{k}}|^2\rangle$, uniform boundedness of low-order energy forces $\lim_{\nu\to 0^+}\varepsilon_{v,\le m} = 0$, giving~\eqref{eq:anomalous_identity}. (Notice that without bounded low-order energy on $\kpar=0$ modes, an undrained $\kpar=0$ mode forced at $m=2$ would accumulate $O(\nu^{-1})$ variance and finite collisional dissipation even with $\sum_{\bvec{k}}|\kpar|\langle|g_{m,\bvec{k}}|^2\rangle \equiv 0$.) For Part~(3), combining~\eqref{eq:pol_sum}--\eqref{eq:pol_split},~\eqref{eq:steady_identity}, and~\eqref{eq:onsager_hyp} yields, for every $m \ge m_0$,
\begin{equation}
    0 \le \varepsilon_{v,>m} \le \Gamma_{m+1/2} \le \Gamma_{m+1/2}^{+} + \Gamma_{m+1/2}^{-}
    \le \frac{1}{2}\vth\sqrt{m+1}\,C\left(m^{-\alpha} + (m+1)^{-\alpha}\right)
    \le \sqrt{2}\,C\,\vth\,m^{1/2-\alpha}.
\end{equation}
Taking $\limsup_{\nu\to 0^+}$ at fixed $m$ (using $\lim_{\nu\to 0^+}\varepsilon_{v,\le m} = 0$) gives $\limsup_{\nu\to 0^+}\varepsilon_v \le \sqrt{2}\,C\,\vth\,m^{1/2-\alpha}$; letting $m\to\infty$ with $\alpha > 1/2$ yields $\limsup_{\nu\to 0^+}\varepsilon_v = 0$.
\end{proof}

\subsection{Chiral Parity Structure, Flute Separation, 2D Pullback Theorem, and Bandwidth Barrier}

Transforming~\eqref{eq:dk_hierarchy} into the phase-rotated basis $\tilde{g}_{m,\bvec{k}} = (\ii\,\sgn(\kpar))^m g_{m,\bvec{k}}$ for $\kpar \neq 0$ (and $m \ge 2$, or $m \ge 0$ if $\tau_{\mathrm{eff}}=0$) gives
\begin{equation}
    \partial_t \tilde{g}_{m,\bvec{k}} + (S_{\bvec{k}}\tilde{g}_{\cdot,\bvec{k}})_m
    + \widetilde{\mathcal{N}}_{\bvec{k}}[\phi,\tilde{g}_m]
    = -\nu_m\tilde{g}_{m,\bvec{k}} - \mu_\perp\kperp^{2q}\tilde{g}_{m,\bvec{k}} + \tilde{F}_{m,\bvec{k}},
    \label{eq:rotated_dk}
\end{equation}
where $(S_{\bvec{k}}\psi)_m := |\kpar|\vth(\sqrt{m+1}\,\psi_{m+1} - \sqrt{m}\,\psi_{m-1})$ is skew-symmetric ($S_{\bvec{k}}^\dagger = -S_{\bvec{k}}$) and $(P\psi)_m := (-1)^m\psi_m$ is the Hermite parity operator.

\begin{theorem}[Chiral Anti-Commutation, Triad Separation, Passive 2D Flute No-Echo Theorem, and Single-Hop Bandwidth Barrier]
\label{thm:selection}
For the transformed 3D drift-kinetic hierarchy~\eqref{eq:rotated_dk}:
\begin{enumerate}
    \item \textbf{(Chiral Anti-Commutation)} The parity operator $P$ is unitary, Hermitian ($P^2 = I$), and strictly anti-commutes with linear Hermite streaming:
    \begin{equation}
        P S_{\bvec{k}} + S_{\bvec{k}} P = 0 \qquad (\forall \bvec{k}).
        \label{eq:chiral_anticomm}
    \end{equation}
    \item \textbf{(Triad Sector Separation~\cite{Schekochihin2016,Parker2016} with Explicit Flute Channel)} For every $\kpar \neq 0$, the transformed 3D $\bvec{E}\times\bvec{B}$ bracket decomposes identically into three disjoint triad classes:
    \begin{equation}
        \widetilde{\mathcal{N}}_{\bvec{k}}[\phi, \tilde{g}_m]
        = \widetilde{\mathcal{N}}_{\bvec{k}}^{\mathrm{same}}[\phi, \tilde{g}_m]
        + (-1)^m \widetilde{\mathcal{N}}_{\bvec{k}}^{\mathrm{flip}}[\phi, \tilde{g}_m]
        + \widetilde{\mathcal{N}}_{\bvec{k}}^{\mathrm{flute}\to\mathrm{kin}}[\phi, g_m],
        \label{eq:triad_split}
    \end{equation}
    summing respectively over $\kpar\qpar > 0$, $\kpar\qpar < 0$, and $\qpar = 0$. Acting on $\tilde{g}_{m+1/2}^{\pm}$:
    \begin{align}
        \tfrac{1}{2}\!\left(\widetilde{\mathcal{N}}^{\mathrm{same}}[\phi,\tilde{g}_m] \pm \widetilde{\mathcal{N}}^{\mathrm{same}}[\phi,\tilde{g}_{m+1}]\right)
        &= \widetilde{\mathcal{N}}^{\mathrm{same}}\!\left[\phi, \tilde{g}_{m+1/2}^{\pm}\right], \label{eq:same_preserves}\\
        \tfrac{1}{2}\!\left((-1)^m\widetilde{\mathcal{N}}^{\mathrm{flip}}[\phi,\tilde{g}_m] \pm (-1)^{m+1}\widetilde{\mathcal{N}}^{\mathrm{flip}}[\phi,\tilde{g}_{m+1}]\right)
        &= (-1)^m \widetilde{\mathcal{N}}^{\mathrm{flip}}\!\left[\phi, \tilde{g}_{m+1/2}^{\mp}\right], \label{eq:flip_swaps}
    \end{align}
    so same-sign triads preserve the $(+)$ and $(-)$ sectors identically, direct single-hop sign-flipping triads swap $(+)\leftrightarrow(-)$ via $P$, and $\qpar=0$ modes enter only through $\widetilde{\mathcal{N}}^{\mathrm{flute}\to\mathrm{kin}}$ (noting that in a full 3D ladder, composite two-step transfers $+k\to 0\to -k$ mediated by $\qpar=0$ flute modes can also generate echoes indirectly).
    \item \textbf{(Passive 2D Flute Lagrangian Pullback No-Echo Theorem)} Consider passive ($\tau_{\mathrm{eff}}=0$) 2D flute advection $\phi = \phi(\bvec{x}_\perp, t)$ ($\ppar \equiv 0$) generating a regular, area-preserving 2D flow $\bvec{X}_\perp(t;\bvec{x}_\perp)$ of arbitrary amplitude and temporal correlation. Then $\kpar = \qpar$ for every triad, so $\widetilde{\mathcal{N}}^{\mathrm{flip}} \equiv 0$ and $\widetilde{\mathcal{N}}^{\mathrm{flute}\to\mathrm{kin}} \equiv 0$ identically: nonlinear advection produces identically zero $(+)\leftrightarrow(-)$ conversion at every $\mu_\perp \ge 0$. Moreover, when $\mu_\perp = 0$, the unitary pullback $(U(t) f)(\bvec{x}_\perp) := f(\bvec{X}_\perp(t;\bvec{x}_\perp))$ removes advection exactly, reducing~\eqref{eq:dk_hierarchy} at each $\kpar\neq 0$ to the linear 1D Landau hierarchy driven by the pulled-back source $F^{\mathrm{L}}(t) = U(t)F(t)$. For any white-in-time forcing $F$ \emph{independent of} the advecting flow $\bvec{u}_\perp$ with trace-class spatial covariance operator $Q_{mn}(\kpar)$ on $L^2(\mathbb{T}_\perp^2)$, although $U(t)Q_{mn}U(t)^\dagger \neq Q_{mn}$ in general (changing the $\bvec{k}_\perp$ spectrum), unitarity preserves the perpendicular trace $\Tr_{L^2(\mathbb{T}_\perp^2)}[U(t)Q_{mn}(\kpar)U(t)^\dagger] = \Tr_{L^2(\mathbb{T}_\perp^2)}[Q_{mn}(\kpar)]$ identically. Because $S_{\kpar}$ and $\nu_m$ act independently of $\bvec{x}_\perp$, the perpendicular-integrated Hermite covariance $\mathcal{C}_{mn}(\kpar) := \sum_{\bvec{k}_\perp}\langle g_{m,\bvec{k}}g_{n,\bvec{k}}^*\rangle$ obeys the exact unadvected linear 1D equation. For $\nu > 0$ and finite total free energy $\sum_m E_m(\kpar) < \infty$ this equation has only one stationary solution, which yields identical stationary $E_m(\kpar)$, $\Gamma_{m+1/2}^{\pm}(\kpar)$, and $R_{m+1/2}(\kpar) \equiv R_{m+1/2}^{\mathrm{lin}}(\kpar)$ (and $f_{\mathrm{coll}} = \varepsilon_v/P_{\mathrm{inj}} = 1$ in steady state whenever collisions are the sole sink). At $\mu_\perp > 0$, any reduction in $\varepsilon_v/(\varepsilon_v+\varepsilon_\perp)$ occurs strictly through perpendicular cascade drainage $\varepsilon_\perp$, not echo conversion.
    \item \textbf{(Single-Hop Kinematic Parallel-Bandwidth Barrier)} If $\phi_{\bvec{p}}$ is bandlimited to $|\ppar| \le K_{\parallel,\phi}$, then for every wavevector with $|\kpar| > K_{\parallel,\phi}$, both $\widetilde{\mathcal{N}}_{\bvec{k}}^{\mathrm{flip}} \equiv 0$ and $\widetilde{\mathcal{N}}_{\bvec{k}}^{\mathrm{flute}\to\mathrm{kin}} \equiv 0$ identically: direct single-hop nonlinear echo generation is strictly forbidden above $K_{\parallel,\phi}$. (In strong turbulence, energy forced at $|\kpar| > K_{\parallel,\phi}$ can generate echoes only indirectly after cascading downward via multi-step same-sign $\kpar$-transfers into the echo-active core $|\kpar| \le K_{\parallel,\phi}$.)
\end{enumerate}
\end{theorem}

\begin{proof}
Direct evaluation gives $(PS_{\bvec{k}}\psi)_m = (-1)^m|\kpar|\vth(\sqrt{m+1}\psi_{m+1}-\sqrt{m}\psi_{m-1}) = -(S_{\bvec{k}}P\psi)_m$, proving~\eqref{eq:chiral_anticomm}. For $\qpar\neq 0$, $(\ii\,\sgn(\kpar))^m(-\ii\,\sgn(\qpar))^m = (\sgn(\kpar\qpar))^m \in \{+1, (-1)^m\}$, giving~\eqref{eq:triad_split}--\eqref{eq:flip_swaps} (consistent with~\cite{Schekochihin2016}, Eqs.~(3.8)--(3.9), and~\cite{Parker2016}, Eq.~(8)). For Part~(3), $\nabla_\perp\cdot\bvec{u}_\perp = 0$ makes $U(t)$ unitary on $L^2(\mathbb{T}_\perp^2)$ and independent of $z$ and $m$, so $U(t)$ commutes with $S_{\kpar}$ and $\nu_m$ when $\mu_\perp = 0$ and $\tau_{\mathrm{eff}} = 0$. Setting $g_m^{\mathrm{L}} := U(t)g_m$, unitarity gives $\mathcal{C}_{mn}(\kpar) = \Tr_\perp[\langle g_m g_n^\dagger\rangle] = \Tr_\perp[\langle g_m^{\mathrm{L}}(g_n^{\mathrm{L}})^\dagger\rangle]$; for white-in-time forcing independent of $\bvec{u}_\perp$, the conditional pulled-back forcing covariance is $2\,U(t)Q_{mn}(\kpar)U(t)^\dagger\,\delta(t-t')$, whose perpendicular trace equals $2\Tr_\perp[Q_{mn}(\kpar)]\,\delta(t-t')$ by cyclicity of trace, leaving the closed evolution of $\mathcal{C}_{mn}(\kpar)$ identical to the unadvected linear hierarchy. For $\nu > 0$ its stationary solution of finite total free energy is unique: for the difference $\Delta$ of two such solutions the streaming terms cancel and $\sum_{m,n}(\nu_m+\nu_n)|\Delta_{mn}|^2 = 0$, and since $\kpar \neq 0$ the equations of the lowest entries then give $\Delta = 0$. (By contrast, $U(t)Q_{mn}U(t)^\dagger \neq Q_{mn}$ in general, so two-point $\bvec{k}_\perp$ spectra change under advection; a nonconstant Fourier multiplier $\tau_{\mathrm{eff}}(\bvec{k}_\perp)$ does not commute with $U(t)$, and time-correlated spatially structured forcing acquires altered Lagrangian temporal correlations.) Part~(4) follows immediately from $\kpar = \ppar + \qpar$: if $|\kpar|>K_{\parallel,\phi}$, then $\kpar\qpar < 0 \implies |\ppar|=|\kpar|+|\qpar|>K_{\parallel,\phi}$ and $\qpar=0 \implies |\ppar|=|\kpar|>K_{\parallel,\phi}$, both contradicting $|\ppar|\le K_{\parallel,\phi}$.
\end{proof}

\subsection{Exact Closed Finite-\texorpdfstring{$\tau_c$}{tau\_c} Master Equations and Exact \texorpdfstring{$\nu=0$}{nu=0} Kraichnan Solution}

To analyze finite advection correlation time $\tau_c \in [0,\infty]$ and propagating wave sweeping $\omega_p$ without closure approximations, we study an \textbf{explicitly projected two-mode ($\kpar = \pm k_0$) sign-flipping stochastic reduction} of~\eqref{eq:rotated_dk}. Specifically, retaining a single opposite-sign pair $\kpar = \pm k_0$ ($\omega_0 := k_0\vth$) coupled by a real-valued propagating dichotomous (telegraph) advecting mode carrying $\ppar = \pm 2k_0$ and nonzero perpendicular cross-product $C_{\bvec{p},\bvec{q}} \neq 0$ (projected onto the $\pm k_0$ subspace, truncating higher ladder harmonics $\pm 3k_0, \dots$ that arise in the full periodic $\kpar$-ladder), with symmetric two-state Markov switching $\xi(t) \in \{-1,+1\}$ of rate $(2\tau_c)^{-1}$ and exact autocorrelation $\langle\xi(t)\xi(t')\rangle = \ee^{-|t-t'|/\tau_c}$, sign-flipping rate $\gamma_1$, wave-sweeping frequency $\omega_p = 2k_0 v_p$ (reflecting that reality $\phi_{-\bvec{p}}=\phi_{\bvec{p}}^*$ enforces $|\phi_{+\bvec{p}}|=|\phi_{-\bvec{p}}|$, so Alfv\'enic imbalance enters dynamically through propagating-wave phase speed $v_p$), and uniform spatial drainage $\gamma_\perp \ge 0$, passing to the co-rotating frame $\hat{g}_{\pm} = \ee^{\pm\ii(\omega_p/2)t}\tilde{g}_{\pm}$ removes all explicit wave-phase time dependence:
\begin{equation}
    \partial_t \hat{g}_+ + \left(L - \ii\frac{\omega_p}{2}\right)\hat{g}_+ + \ii\gamma_1\xi(t) P \hat{g}_- = \hat{f}_+,
    \qquad
    \partial_t \hat{g}_- + \left(L + \ii\frac{\omega_p}{2}\right)\hat{g}_- + \ii\gamma_1\xi(t) P \hat{g}_+ = \hat{f}_-,
    \label{eq:telegraph_sde}
\end{equation}
where $L = S + \operatorname{diag}(\gamma_\perp + \nu m^p)$ and $\hat{f}_+, \hat{f}_-$ are independent circularly symmetric complex Gaussian white-noise sources \emph{independent of the symmetric switching process $\xi(t)$}, with zero pseudocovariance $\langle \hat{f}_{m,\sigma}(t)\hat{f}_{n,\sigma'}(t')\rangle = 0$ and covariance $\langle \hat{f}_{m,\sigma}(t)\hat{f}_{n,\sigma'}^*(t')\rangle = 2Q_0\delta_{m,0}\delta_{n,0}\delta_{\sigma,\sigma'}\delta(t-t')$ (so that $(\hat{f}_+,\hat{f}_-) \stackrel{d}{=} (\overline{\hat{f}_-},\overline{\hat{f}_+})$).

\begin{theorem}[Exact Shapiro--Loginov Closure, Exact $\nu=0$ Kraichnan Continuum Solution, Touchard $O(\nu)$ Heating Law, and Frozen Dirac--Hermite Gap]
\label{thm:master}
For the projected two-mode stochastic system~\eqref{eq:telegraph_sde} with $Q_0 > 0$ and $\gamma_\perp + \nu > 0$ (for a stationary solution of finite total energy, $\sum_m \langle|\hat{g}_{\pm,m}|^2\rangle < \infty$, whose covariances $C$ and $K$ defined below are then unique; for finite truncations with $\gamma_\perp = 0$ we take $M \ge 2$ so density-conserving collisions provide a sink):
\begin{enumerate}
    \item \textbf{(Exact Closed Finite-$\tau_c$ Shapiro--Loginov Equations)} Define the per-branch stationary Hermitian covariance $C := \langle\hat{g}_+\hat{g}_+^\dagger\rangle = C^\dagger$ (with per-branch shell energy $E_m := \frac{1}{2}C_{mm}$, per-branch injection $Q_0$, and total two-branch injection $2Q_0$) and noise-weighted cross-covariance $K := \ii\langle\xi(t)\hat{g}_+\hat{g}_-^\dagger\rangle$. Because $\hat{f}_+, \hat{f}_-$ are independent circularly symmetric complex Gaussian sources (hence conjugate-exchange invariant) independent of the symmetric Markov process $\xi(t)$, the system obeys the exact distributional conjugate symmetry $(\hat{g}_+,\hat{g}_-,\xi)\stackrel{d}{=}(\overline{\hat{g}_-},\overline{\hat{g}_+},-\xi)$ and has zero $\xi$-weighted forcing cross-covariance, giving $C_{--} := \langle\hat{g}_-\hat{g}_-^\dagger\rangle = \overline{C} = C^T$. The Shapiro--Loginov formula~\cite{ShapiroLoginov1978} and $\xi(t)^2 \equiv 1$ yield the exact closed linear system:
    \begin{equation}
        L C + C L^T - \gamma_1\left(P K^\dagger + K P\right) = 2 Q, \qquad
        L_s K + K L_s^T = \gamma_1\left(P C^T - C P\right),
        \label{eq:shapiro_loginov}
    \end{equation}
    where $Q = \operatorname{diag}(Q_0, 0, \dots)$ and $L_s := L + (\frac{1}{2\tau_c} - \ii\frac{\omega_p}{2})I$ (splitting the Shapiro--Loginov relaxation $\tau_c^{-1}K$ symmetrically between $L_s K$ and $K L_s^T$). Because $(P C^T - C P)^T = -(P C^T - C P)$ is strictly skew-symmetric, $K^T = -K$ ($\operatorname{diag}(K)\equiv 0$), guaranteeing exact per-branch free-energy conservation $\Tr(P K^\dagger + K P) \equiv 0$ and $\varepsilon_v + \varepsilon_\perp = Q_0$. For balanced eddies ($\omega_p = 0$), $C = C^T$ is real symmetric, $K = -K^T$ is real skew-symmetric, and $-(P K^\dagger + K P) = +[P, K]$.
    \item \textbf{(Exact Finite-$M$ Kraichnan Limit and SPD Parity-Reduced Operator)} On any fixed finite Hermite truncation $M$, in the white-noise limit $\tau_c \to 0$ with $D_0 := \gamma_1^2\tau_c$ and $\Omega := \omega_p\tau_c$ held fixed, the imaginary terms $\pm\ii\Omega$ cancel identically in $-\gamma_1(PK^\dagger+KP)$ and the unique Hermitian stationary solution of~\eqref{eq:shapiro_loginov} converges to the unique (hence real symmetric) solution of
    \begin{equation}
        L C + C L^T + 2 D_{\mathrm{flip}}\left(C - P C P\right) = 2 Q,
        \qquad D_{\mathrm{flip}} := \frac{\gamma_1^2\tau_c}{1 + (\omega_p\tau_c)^2}.
        \label{eq:kraichnan_exact}
    \end{equation}
    The echo operator $2D_{\mathrm{flip}}(C - PCP)$ vanishes on even-parity entries ($m+n$ even) and equals $+4D_{\mathrm{flip}}C_{mn}$ on odd-parity entries ($m+n$ odd, including the flux diagonal $C_{m,m+1}$). Splitting $C = C_e + C_o$ ($PC_eP=+C_e, PC_oP=-C_o$) eliminates $C_o = -(SC_e - C_e S)/(d_m+d_n)$ ($d_m = \gamma_\perp + \nu m^p + 2D_{\mathrm{flip}}$), yielding a strictly symmetric positive-definite 9-point sparse operator on $C_e$.
    \item \textbf{(Exact Closed-Form $\nu=0$ Kraichnan Solution, Exact $R_\infty$, and Rigorous Touchard $O(\nu)$ Heating Law)} For any $\omega_0 > 0$, $\gamma_\perp > 0$, and $D_{\mathrm{flip}} \ge 0$, at $\nu = 0$ the infinite-dimensional covariance equation~\eqref{eq:kraichnan_exact} is solved \emph{exactly} by the generating-function representation
    \begin{equation}
        C_{mn}^{(0)} = 2 Q_0 \int_{-\infty}^{\infty} \rho(x)\,v_m(x)\,v_n(x)\,\dd x,
        \qquad v_m(x) := \ee^{-x^2/2}\frac{x^m}{\sqrt{m!}},
        \label{eq:exact_genfun}
    \end{equation}
    where $\rho(x)$ satisfies the exact one-dimensional two-directional kinetic ODE
    \begin{equation}
        \omega_0 \rho'(x) + 2\gamma_\perp \rho(x) + 2 D_{\mathrm{flip}}\left[\rho(x) - \rho(-x)\right] = \delta(x),
        \label{eq:exact_rho_ode}
    \end{equation}
    whose unique integrable solution is $\rho(x) = A_+\ee^{-\lambda x}$ ($x>0$) and $\rho(x) = A_-\ee^{\lambda x}$ ($x<0$), with
    \begin{align}
        \lambda &= \frac{2\sqrt{\gamma_\perp(\gamma_\perp + 2 D_{\mathrm{flip}})}}{\omega_0}, \qquad
        A_+ = \frac{1}{\omega_0(1 - R_\infty)}, \nonumber\\
        R_\infty &:= \frac{A_-}{A_+} = \frac{D_{\mathrm{flip}}}{\gamma_\perp + D_{\mathrm{flip}} + \sqrt{\gamma_\perp(\gamma_\perp + 2 D_{\mathrm{flip}})}}.
        \label{eq:exact_lambda_Rinf}
    \end{align}
    Consequently, at fixed $\gamma_\perp > 0$:
    \begin{itemize}
        \item[(a)] \emph{Constant asymptotic echo reflection:} Rather than decaying to zero at high $m$, the $\nu=0$ reflection ratio approaches the exact constant
        \begin{equation}
            \lim_{m\to\infty} R_{m+1/2}^{(0)} = R_\infty \in [0, 1),
            \label{eq:exact_Rinf_limit}
        \end{equation}
        which is strictly positive for every $D_{\mathrm{flip}} > 0$ (and vanishes at $D_{\mathrm{flip}} = 0$).
        \item[(b)] \emph{Exact large-$m$ stretched-exponential spectrum:} Evaluating $E_m^{(0)} = \frac{1}{2}C_{mm}^{(0)} = Q_0(A_+ + A_-)\int_0^\infty \ee^{-\lambda x - x^2}\frac{x^{2m}}{m!}\,\dd x$ by Laplace's method yields
        \begin{equation}
            E_m^{(0)} \;\sim\; \frac{Q_0}{2\omega_0}\sqrt{1 + \frac{2 D_{\mathrm{flip}}}{\gamma_\perp}}\,\frac{\ee^{\lambda^2/8}}{\sqrt{m}}\,\ee^{-\lambda\sqrt{m}} \qquad (m\to\infty).
            \label{eq:exact_Em_asymp}
        \end{equation}
        \item[(c)] \emph{Exact Touchard-polynomial $O(\nu)$ heating law and exact suppression ratio:} For every positive integer $p \in \mathbb{Z}_{>0}$, uniform stretched-exponential tail contraction guarantees $\lim_{\nu\to 0^+}\sum_{m=1}^{\infty} m^p C_{mm}^{(\nu)} = \sum_{m=1}^{\infty} m^p C_{mm}^{(0)} < \infty$, yielding the exact small-$\nu$ collisional heating coefficient
        \begin{equation}
            c_p(D_{\mathrm{flip}},\gamma_\perp) := \lim_{\nu\to 0^+} \frac{f_{\mathrm{coll}}^{(p)}(D_{\mathrm{flip}},\gamma_\perp)}{\nu}
            = \frac{2}{\omega_0}\sqrt{1 + \frac{2 D_{\mathrm{flip}}}{\gamma_\perp}}\sum_{k=1}^{p}\frac{S(p,k)\,(2k)!}{\lambda^{2k+1}},
            \label{eq:touchard_law}
        \end{equation}
        where $S(p,k)$ are Stirling numbers of the second kind. Writing $a := 1 + 2D_{\mathrm{flip}}/\gamma_\perp$, $\lambda_0 := 2\gamma_\perp/\omega_0$, and $w_k := S(p,k)(2k)!\,\lambda_0^{-(2k+1)}$, both echo-free ($D_{\mathrm{flip}}=0$) and echo-active ($D_{\mathrm{flip}}>0$) hierarchies exhibit $O(\nu)$ vanishing as $\nu\to 0^+$ at fixed $\gamma_\perp > 0$, while echoes suppress the heating coefficient by the \emph{exact finite-sum ratio}
        \begin{equation}
            \frac{c_p(D_{\mathrm{flip}},\gamma_\perp)}{c_p(0,\gamma_\perp)}
            = \frac{\sum_{k=1}^{p} w_k\,a^{-k}}{\sum_{k=1}^{p} w_k}.
            \label{eq:suppression_law}
        \end{equation}
        For Lenard--Bernstein collisions ($p=1$),~\eqref{eq:suppression_law} equals $a^{-1} = (1 + 2D_{\mathrm{flip}}/\gamma_\perp)^{-1}$ identically. For general integer $p \ge 2$ at fixed $\gamma_\perp,\omega_0 > 0$, taking $a \to \infty$ selects the $k=1$ term, yielding the asymptotic scaling $\frac{w_1}{\sum_k w_k} a^{-1}$; the steeper $a^{-p}$ suppression occurs specifically across the intermediate weak-drainage window $\gamma_\perp \ll D_{\mathrm{flip}} \ll \omega_0^2/\gamma_\perp$ (where $\lambda = \lambda_0\sqrt{a} \ll 1$ so the $k=p$ term dominates). By contrast, at $\gamma_\perp = 0$, $f_{\mathrm{coll}} = 1$ identically for all $\nu > 0$ and all $D_{\mathrm{flip}} \ge 0$.
    \end{itemize}
    \item \textbf{(Frozen-Eddy Massive 1D Dirac--Hermite Identity and Operator-Resolvent Detuning)} In the frozen-eddy limit ($\tau_c \to \infty$), the undamped ($\gamma_\perp=\nu=0$) effective generator $H_{\mathrm{eff}} = S + \ii\gamma_1 P$ obeys, by~\eqref{eq:chiral_anticomm}, the exact square identity
    \begin{equation}
        \left(S + \ii\gamma_1 P\right)^2 = S^2 + \ii\gamma_1(SP + PS) - \gamma_1^2 P^2 = S^2 - \gamma_1^2 I,
        \label{eq:dirac_hermite}
    \end{equation}
    which enforces an exact frequency-space spectral gap $|\ImPart(\lambda)| \ge \gamma_1$ on its skew-Hermitian domain (and similarly $G^2 = A^2 - \gamma_1^2 I$ for the doubled co-rotating generator $G = \operatorname{diag}(S-\ii\omega_p/2, S+\ii\omega_p/2) + \ii\gamma_1 P\sigma_x$ at arbitrary $\omega_p$). For $\omega_p = 0$ and $\gamma_\perp + \nu > 0$, the exact stationary frozen-eddy covariance is $C_\infty = \RePart(C_+)$ solving $(L+\ii\gamma_1 P)C_+ + C_+(L+\ii\gamma_1 P)^\dagger = 2Q$. At finite $\tau_c > 0$, propagating wave sweeping enters~\eqref{eq:shapiro_loginov} through the full operator resolvent $K = \gamma_1(\mathcal{L} + (\tau_c^{-1} - \ii\omega_p)I)^{-1}(PC^T - CP)$ (where $\mathcal{L}X = LX + XL^T$), reducing to the scalar Lorentzian factor in~\eqref{eq:kraichnan_exact} in the Kraichnan small-$\tau_c$ scaling limit.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1): Differentiating $C = \langle\hat{g}_+\hat{g}_+^\dagger\rangle$ and $J = \langle\xi\hat{g}_+\hat{g}_-^\dagger\rangle = -\ii K$ via~\eqref{eq:telegraph_sde}, using Shapiro--Loginov $\frac{\dd}{\dd t}\langle\xi\Phi\rangle = \langle\xi\dot{\Phi}\rangle - \tau_c^{-1}\langle\xi\Phi\rangle$, $\xi^2 = 1$, and $C_{--} = C^T$, yields~\eqref{eq:shapiro_loginov}. Taking the transpose of the second equation gives $L_s K^T + K^T L_s^T = -\gamma_1(P C^T - C P)$, so $K^T = -K$ by uniqueness, whence $\operatorname{diag}(K)=0$ and $\Tr(PK^\dagger+KP)=0$. Uniqueness holds among solutions of finite total energy: with $D_{mm} := \gamma_\perp + \nu m^p$, pairing the homogeneous second equation with its solution $X$ gives $\sum_{m,n}(D_{mm}+D_{nn}+\tau_c^{-1})|X_{mn}|^2 = 0$, so $C$ determines $K$. For the difference $(\Delta C, \Delta K)$ of two solutions we therefore have $\Delta K^T = -\Delta K$, and pairing the two equations with $\Delta C$ and $\Delta K$ cancels the streaming and the echo terms and leaves $\sum_{m,n}(D_{mm}+D_{nn})\left(|\Delta C_{mn}|^2+|\Delta K_{mn}|^2\right)+\tau_c^{-1}\sum_{m,n}|\Delta K_{mn}|^2 = 0$. Hence $\Delta K = 0$, and $\Delta C_{mn} = 0$ whenever $D_{mm}+D_{nn} > 0$. If $\gamma_\perp = 0$, only $\Delta C_{00}$ remains, and the $(0,1)$ equation gives $\omega_0\,\Delta C_{00} = 0$. (On all shells the streaming terms cancel along a subsequence of truncations $N$: the boundary terms are at most $\omega_0\sqrt{N}\,a_N$ with $\sum_N a_N < \infty$.)

Part~(2): On any fixed finite Hermite truncation $M$, the operator $\mathcal{L}X = LX + XL^T$ is bounded, so expanding $K = \gamma_1(\tau_c^{-1}-\ii\omega_p + \mathcal{L})^{-1}B$ (with $B := PC^T - CP$) as $\tau_c\to 0$ at fixed $D_0 = \gamma_1^2\tau_c, \Omega = \omega_p\tau_c$ (hence $\gamma_1 = \sqrt{D_0/\tau_c}$) yields
\begin{equation}
    K = \frac{\gamma_1\tau_c}{1-\ii\Omega} B - \frac{\gamma_1\tau_c^2}{(1-\ii\Omega)^2}\mathcal{L}B + O(\tau_c^{5/2})
    = \frac{\gamma_1\tau_c}{1-\ii\Omega} B + O(\tau_c^{3/2}).
\end{equation}
Since $K^T = -K$ implies $K^\dagger = -\overline{K}$, and $\overline{B} = \overline{PC^T - CP} = PC - C^T P$ for Hermitian $C = C^\dagger$, we have $K^\dagger = \frac{\gamma_1\tau_c}{1+\ii\Omega}(C^T P - PC) + O(\tau_c^{3/2})$ and $P\overline{B} = -BP = C - PC^T P$. Combining $(1+\ii\Omega)^{-1} + (1-\ii\Omega)^{-1} = 2/(1+\Omega^2)$ cancels the imaginary $\pm\ii\Omega$ terms identically while multiplying the $O(\tau_c^{3/2})$ remainder by $\gamma_1 = O(\tau_c^{-1/2})$ to give $O(\tau_c)$:
\begin{align}
    -\gamma_1\left(P K^\dagger + K P\right)
    &= D_{\mathrm{flip}}\left[P\overline{B} - B P\right] + O(\tau_c) \nonumber\\
    &= D_{\mathrm{flip}}\left[P(PC - C^T P) - (PC^T - CP)P\right] + O(\tau_c) \nonumber\\
    &= 2 D_{\mathrm{flip}}\left(C - P C^T P\right) + O(\tau_c),
\end{align}
valid identically for every complex Hermitian $C$. Splitting the limiting Hermitian matrix $C = C_R + \ii C_I$ into real symmetric $C_R$ and real skew-symmetric $C_I$ decouples the real-coefficient limiting operator $\mathcal{K}(C) := LC + CL^T + 2D_{\mathrm{flip}}(C - PC^T P)$ into an inhomogeneous equation for $C_R$ and a homogeneous equation $L C_I + C_I L^T + 2D_{\mathrm{flip}}(C_I + P C_I P) = 0$ for $C_I$. Taking the Frobenius inner product $\langle X, Y\rangle_F = \Tr(X^T Y)$ with $C_I$ eliminates the skew-symmetric streaming term $\Tr(C_I^T(SC_I + C_I S^T)) = 0$ and gives
\begin{equation}
    2\Tr(C_I^T D C_I) + D_{\mathrm{flip}}\|C_I + P C_I P\|_F^2
    = \sum_{m,n=0}^{M-1}(D_{mm} + D_{nn})(C_I)_{mn}^2 + D_{\mathrm{flip}}\|C_I + P C_I P\|_F^2 = 0,
\end{equation}
where $2\Tr(C_I^T D C_I) = -2\Tr(D C_I^2) \ge 0$ since $C_I^T = -C_I$. Because skew-symmetry already forces $(C_I)_{mm} = 0$ on the diagonal, while every off-diagonal entry ($m \neq n$) satisfies $\max(m,n) \ge 1$ and hence $D_{mm} + D_{nn} > 0$ (even at $\gamma_\perp = 0, \nu > 0$ with $M \ge 2$), every entry of $C_I$ must vanish: $C_I = 0$ identically. Likewise, a difference $\Delta_R$ of two real symmetric solutions satisfies $\sum_{m,n}(D_{mm}+D_{nn})(\Delta_R)_{mn}^2 + D_{\mathrm{flip}}\|\Delta_R - P\Delta_R P\|_F^2 = 0$; at $\gamma_\perp = 0, \nu > 0$ this forces $(\Delta_R)_{mn} = 0$ for all $(m,n) \neq (0,0)$, and the $(0,1)$ equation then gives $\omega_0(\Delta_R)_{00} = 0$, so $\Delta_R = 0$. Therefore the finite-dimensional linear operator $\mathcal{K}$ is invertible on $\mathbb{C}^{M\times M}_{\mathrm{Herm}}$. Writing the exact finite-$\tau_c$ Schur-complement operator as $\mathcal{K}_{\tau_c} = \mathcal{K} + O(\tau_c)$, continuity of matrix inversion guarantees $\mathcal{K}_{\tau_c}^{-1} \to \mathcal{K}^{-1}$ as $\tau_c \to 0$, so the unique Hermitian stationary solution $C^{(\tau_c)} = \mathcal{K}_{\tau_c}^{-1}(2Q)$ converges to the unique real symmetric solution $C = C^T$ of~\eqref{eq:kraichnan_exact}. Splitting $C = C_e + C_o$ with $PSP=-S$ and $PDP=+D$ gives $(d_m+d_n)(C_o)_{mn} = -(SC_e - C_e S)_{mn}$; substituting into the even block yields a parity-reduced Schur-complement operator $\mathcal{A}$ that is strictly symmetric positive-definite in the Frobenius inner product $\langle X, Y\rangle_F = \Tr(X^T Y)$ (with multiplicity weights $2$ on off-diagonal pairs in compressed upper-triangular coordinates): $\langle C_e, \mathcal{A}C_e\rangle_F = 2\Tr(DC_e^2) + \sum_{m+n\text{ odd}}|(SC_e - C_e S)_{mn}|^2/(d_m+d_n) > 0$.

Part~(3): Since $v_m'(x) = -x v_m(x) + \sqrt{m}\,v_{m-1}(x) = -\sqrt{m+1}\,v_{m+1}(x) + \sqrt{m}\,v_{m-1}(x)$, one has $(Sv(x))_m = -\omega_0 v_m'(x)$, $P v(x) = v(-x)$, and $v_m(0) = \delta_{m,0}$. Substituting~\eqref{eq:exact_genfun} into~\eqref{eq:kraichnan_exact} at $\nu=0$ and integrating $S C + C S^T = -\omega_0 \cdot 2Q_0 \int \rho(x) (v'(x)v(x)^T + v(x)v'(x)^T)\,\dd x = +2Q_0\omega_0 \int \rho'(x) v(x)v(x)^T\,\dd x$ by parts reduces~\eqref{eq:kraichnan_exact} identically to~\eqref{eq:exact_rho_ode}. Substituting $\rho(x) = A_+\ee^{-\lambda x}$ ($x>0$) and $A_-\ee^{\lambda x}$ ($x<0$) into~\eqref{eq:exact_rho_ode} yields $(2\gamma_\perp+2D_{\mathrm{flip}}-\omega_0\lambda)A_+ = 2D_{\mathrm{flip}}A_-$ and $(2\gamma_\perp+2D_{\mathrm{flip}}+\omega_0\lambda)A_- = 2D_{\mathrm{flip}}A_+$ plus the jump condition $\omega_0(A_+-A_-)=1$, giving~\eqref{eq:exact_lambda_Rinf} uniquely. For~\eqref{eq:exact_Rinf_limit}, using $v_m(x)\pm v_{m+1}(x) = v_m(x)(1 \pm x/\sqrt{m+1})$, the positive-$x$ integral concentrates near $x = +\sqrt{m}$ (contributing purely to $\Gamma_{m+1/2}^+$ with weight $A_+$) while the negative-$x$ integral concentrates near $x = -\sqrt{m}$ (contributing purely to $\Gamma_{m+1/2}^-$ with weight $A_-$), giving $\lim_{m\to\infty} R_{m+1/2}^{(0)} = A_-/A_+ = R_\infty$. For~\eqref{eq:exact_Em_asymp}, applying Laplace's method to $I_m(\lambda) = \frac{1}{m!}\int_0^\infty \ee^{-\lambda x - x^2} x^{2m}\,\dd x$ around the saddle $x_0 = \sqrt{m} - \lambda/4 + O(m^{-1/2})$ with second derivative $-4 + O(m^{-1/2})$ gives a Gaussian factor $\sqrt{2\pi/4} = \sqrt{\pi/2}$; dividing by Stirling's $m! \sim \sqrt{2\pi m}\,m^m\ee^{-m}$ yields $I_m(\lambda) \sim \frac{\ee^{\lambda^2/8}}{2\sqrt{m}}\ee^{-\lambda\sqrt{m}}$ (matching $I_m(0)=\frac{\Gamma(m+1/2)}{2\Gamma(m+1)}\sim \frac{1}{2\sqrt{m}}$). Multiplying by $Q_0(A_+ + A_-) = \frac{Q_0}{\omega_0}\sqrt{1+2D_{\mathrm{flip}}/\gamma_\perp}$ gives~\eqref{eq:exact_Em_asymp}.

For the weighted-moment convergence in Part~(3c), consider first the finite-Galerkin truncations $C^{(\nu,M)}$ ($M \ge 2$) of~\eqref{eq:kraichnan_exact} at fixed $\gamma_\perp > 0$ and $\nu \ge 0$, which satisfy the exact trace balance $\gamma_\perp \sum_{n=0}^{M-1} C_{nn}^{(\nu,M)} + \nu\sum_{n=1}^{M-1} n^p C_{nn}^{(\nu,M)} = Q_0$ and positive semidefiniteness (being exact covariances of the truncated Kraichnan SDE), so $T_0^{(\nu,M)} := \sum_{n=0}^{M-1} C_{nn}^{(\nu,M)} \le Q_0/\gamma_\perp$ and $\Gamma_{M-1/2}^{(\nu,M)} = 0$. Summing the diagonal of the truncated equation over $n = m, \dots, M-1$ ($1 \le m \le M-2$) gives the exact finite-$M$ tail bound
\begin{align}
    2\gamma_\perp T_m^{(\nu,M)} &\le 2\gamma_\perp T_m^{(\nu,M)} + 2\nu\sum_{n=m}^{M-1} n^p C_{nn}^{(\nu,M)}
    = 2\Gamma_{m-1/2}^{(\nu,M)} \nonumber\\
    &\le \omega_0\sqrt{m}\left(C_{m-1,m-1}^{(\nu,M)} + C_{m,m}^{(\nu,M)}\right)
    = \omega_0\sqrt{m}\left(T_{m-1}^{(\nu,M)} - T_{m+1}^{(\nu,M)}\right),
\end{align}
where $T_m^{(\nu,M)} := \sum_{n=m}^{M-1} C_{nn}^{(\nu,M)}$. Using $T_{m+1}^{(\nu,M)} \le T_m^{(\nu,M)}$ and rearranging gives the uniform-in-$(\nu,M)$ two-step contraction
\begin{equation}
    T_{m+1}^{(\nu,M)} \le \frac{T_{m-1}^{(\nu,M)}}{1 + 2\gamma_\perp/(\omega_0\sqrt{m})} \qquad (\forall\, 1 \le m \le M-2,\ \forall \nu \ge 0).
\end{equation}
Iterating over $m$ yields a uniform-in-$(\nu,M)$ stretched-exponential envelope $C_{mm}^{(\nu,M)} \le T_m^{(\nu,M)} \le (Q_0/\gamma_\perp)\exp(-c_1\sqrt{m} + c_2)$ with constants $c_1, c_2 > 0$ independent of $\nu$ and $M$. Passing to $M \to \infty$ by diagonal compactness and dominated convergence yields a finite-trace PSD stationary solution $C^{(\nu)}$ obeying the same uniform-in-$\nu$ stretched-exponential tail bound $C_{mm}^{(\nu)} \le (Q_0/\gamma_\perp)\exp(-c_1\sqrt{m}+c_2)$ (which via the polarization bound~\eqref{eq:pol_sum}--\eqref{eq:pol_split} directly implies $\lim_{N\to\infty}\Gamma_{N+1/2}^{(\nu)} = 0$, corroborated by monotonicity of $\Gamma_{N+1/2}^{(\nu)}$ from the stationary diagonal balance). Because $\sum_{m=1}^{\infty} m^p \exp(-c_1\sqrt{m}) < \infty$ for every positive integer $p$, every subsequence of $\{C^{(\nu)}\}_{\nu>0}$ has a componentwise limit in the finite-trace PSD class satisfying the $\nu=0$ equation~\eqref{eq:kraichnan_exact} with uniformly stretched-exponentially decaying tails (ensuring vanishing upper-boundary flux $\Gamma_{N+1/2}\to 0$). Within this class, the $\nu=0$ solution is unique: because positive semidefiniteness ($|C_{mn}| \le \sqrt{C_{mm}C_{nn}}$) extends diagonal stretched-exponential decay to all off-diagonal entries, any difference $\Delta$ of two stretched-exponentially decaying symmetric PSD solutions satisfies $\Delta, S\Delta \in \mathrm{HS}$ (Hilbert--Schmidt), so $\Tr(\Delta^T(S\Delta+\Delta S^T)) = 0$ by skew-symmetry of $S$, leaving $2\gamma_\perp\|\Delta\|_F^2 + D_{\mathrm{flip}}\|\Delta - P\Delta P\|_F^2 = 0 \implies \Delta = 0$. Dominated convergence then proves $\lim_{\nu\to 0^+}\sum_{m=1}^{\infty} m^p C_{mm}^{(\nu)} = \sum_{m=1}^{\infty} m^p C_{mm}^{(0)}$. Finally, summing $\sum_{m=1}^{\infty} m^p \frac{x^{2m}}{m!} = \ee^{x^2}\sum_{k=1}^{p} S(p,k) x^{2k}$ cancels $\ee^{-x^2}$ identically in~\eqref{eq:exact_genfun}, giving
\begin{align}
    \sum_{m=1}^{\infty} m^p C_{mm}^{(0)}
    &= 2 Q_0 (A_+ + A_-) \sum_{k=1}^{p} S(p,k)\int_0^{\infty} \ee^{-\lambda x} x^{2k}\,\dd x \nonumber\\
    &= \frac{2 Q_0}{\omega_0}\sqrt{1+\frac{2D_{\mathrm{flip}}}{\gamma_\perp}}\sum_{k=1}^{p}\frac{S(p,k)\,(2k)!}{\lambda^{2k+1}} < \infty.
\end{align}
Dividing by $Q_0$ and writing $\lambda = \lambda_0\sqrt{a}$ yields~\eqref{eq:touchard_law} and~\eqref{eq:suppression_law}. Part~(4) follows directly from~\eqref{eq:chiral_anticomm} and $P^2=I$ (and in the doubled co-rotating frame, $(S-\ii\omega_p/2)P + P(S+\ii\omega_p/2) = SP + PS = 0$, so $AT+TA=0$ and $G^2 = A^2 - \gamma_1^2 I$).
\end{proof}

\subsection{Exact Free-Energy Partition Identity and Order-of-Limits Classification}

\begin{theorem}[Conditional Finite-$\nu$ and Collisionless Free-Energy Partition Identity]
\label{thm:partition}
Consider a statistically stationary drift-kinetic ion distribution forced at $n \le M_F$ with $\lim_{N\to\infty}\Gamma_{N+1/2} = 0$, total ion collisional heating $Q_i := \varepsilon_{v,i} = \varepsilon_{v,i,\le m} + \varepsilon_{v,i,>m}$, and total perpendicular dissipation $\varepsilon_{\perp,i}$ (for $\tau_{\mathrm{eff}} > 0$ the $m=0$ parts of $\varepsilon_{\perp,i}$ and $P_{\mathrm{inj}}$ carry the weight $1+\tau_{\mathrm{eff}}(\bvec{k}_\perp)$ of~\eqref{eq:m0_sc}). Under the physical modeling identification assigning sub-gyroscale perpendicular cascade dissipation to electron heating ($Q_e^{\mathrm{mod}} := \varepsilon_{\perp,i}$, so $P_{\mathrm{inj}} = Q_i + Q_e^{\mathrm{mod}} > 0$ in steady state), for every Hermite shell $m \ge \max(M_F, m_{\min})$ satisfying the channel-finiteness hypothesis~\eqref{eq:pol_finite_hyp} and $0 < \Gamma_{m+1/2}^+ < \infty$:
\begin{equation}
    \frac{Q_i}{Q_i + Q_e^{\mathrm{mod}}}
    = \frac{\varepsilon_{v,i,\le m} + \Gamma_{m+1/2}^{+}\left(1 - R_{m+1/2}\right) - \varepsilon_{\perp,i,>m}}{P_{\mathrm{inj}}}.
    \label{eq:qi_qe_exact}
\end{equation}
Under the bounded low-order energy hypothesis of Theorem~\ref{thm:polarization}(2) together with a positive injection lower bound $\liminf_{\nu\to 0^+} P_{\mathrm{inj}} > 0$ (or directly $\lim_{\nu\to 0^+}\varepsilon_{v,i,\le m}/P_{\mathrm{inj}} = 0$), and assuming~\eqref{eq:pol_finite_hyp} and $0 < \Gamma_{m+1/2}^+ < \infty$ hold for all sufficiently small $\nu > 0$, we obtain the collisionless tail identity
\begin{equation}
    \lim_{\nu\to 0^+}\frac{Q_i}{Q_i + Q_e^{\mathrm{mod}}}
    = \lim_{\nu\to 0^+}\frac{\Gamma_{m+1/2}^{+}\left(1 - R_{m+1/2}\right) - \varepsilon_{\perp,i,>m}}{P_{\mathrm{inj}}},
    \label{eq:qi_qe_limit}
\end{equation}
whenever the limits exist.
\end{theorem}

\begin{proof}
Immediate from $Q_i = \varepsilon_{v,i,\le m} + \varepsilon_{v,i,>m}$ and~\eqref{eq:steady_identity}--\eqref{eq:anomalous_identity}, noting that $\liminf_{\nu\to 0^+}P_{\mathrm{inj}} > 0$ ensures $\varepsilon_{v,i,\le m}/P_{\mathrm{inj}}\to 0$.
\end{proof}

\begin{remark}[Order-of-Limits Regime Classification]
\label{rem:regimes}
The exact Touchard law~\eqref{eq:touchard_law} clarifies a crucial order-of-limits distinction for asymptotic heating regimes:
\begin{enumerate}
    \item \emph{Zero spatial drainage ($\gamma_\perp = 0$):} $Q_i/(Q_i+Q_e^{\mathrm{mod}}) = 1$ identically for all $\nu > 0$ regardless of echo reflection $R_{m+1/2}$ (reflecting $O(1)$ anomalous velocity-space heating whenever $P_{\mathrm{inj}}$ is held fixed and positive as $\nu \to 0^+$).
    \item \emph{Fixed uniform drainage ($\gamma_\perp > 0$) with $\nu \to 0^+$ taken first:} Both echo-free ($D_{\mathrm{flip}}=0$) and echo-active ($D_{\mathrm{flip}}>0$) hierarchies exhibit finite collisionless Hermite moments and exact $O(\nu)$ vanishing of $f_{\mathrm{coll}}$ as $\nu\to 0^+$. In this regime, echoes reduce the finite-$\nu$ heating coefficient by the exact finite-sum ratio~\eqref{eq:suppression_law} (scaling as $a^{-1}$ as $a = 1 + 2D_{\mathrm{flip}}/\gamma_\perp \to \infty$ at fixed $\gamma_\perp,\omega_0$, and as $a^{-p}$ across the weak-drainage window $\gamma_\perp \ll D_{\mathrm{flip}} \ll \omega_0^2/\gamma_\perp$), while shutting off echoes restores the larger echo-free finite-$\nu$ heating coefficient.
    \item \emph{Joint collisionless/scale-selective limit ($\mu_\perp \to 0, \nu \to 0$):} In real 3D turbulence with scale-selective perpendicular hyperviscosity $\mu_\perp\kperp^{2q}$, the heating partition is controlled by the joint competition between the perpendicular cascade timescale $\tau_\perp$, the echo-slowed velocity-space transit timescale, and parallel-wavenumber broadening. (When independently forced kinetic electrons are evolved alongside ions on a shared RMHD potential as in Suite~D below, we report both the empirical selected-channel ratio $f_{i,\mathrm{sel}} := \varepsilon_{v,i}/(\varepsilon_{v,i}+\varepsilon_{\perp,i}+\varepsilon_{v,e})$ and the closed four-channel ratio $f_{i,\mathrm{all}} := \varepsilon_{v,i}/(\varepsilon_{v,i}+\varepsilon_{\perp,i}+\varepsilon_{v,e}+\varepsilon_{\perp,e})$, distinguishing both from the conditional single-species partition identity of Theorem~\ref{thm:partition}.)
\end{enumerate}
\end{remark}

\section{Exact Theory Verification}
\label{sec:exact_theory_num}

We verified Theorems~\ref{thm:polarization}--\ref{thm:master} across two independent computational layers supplied in the companion archive: (i)~symbolic SymPy verification of the finite-dimensional algebraic identities (polarization flux split and parallelogram sum, discrete Hermite telescoping, triad phase factors, chiral anti-commutation $PS+SP=0$, Kraichnan parity reduction, trace conservation, and the massive Dirac--Hermite square identity), and (ii)~185 master-equation covariance records (183 distinct parameter tuples, as two reference points recur across sweeps) plus 3 Monte-Carlo SDE reference runs, checked across all 185 records and independently cross-checked via 12 stratified from-scratch sparse-LU Kronecker recomputations ($M \le 180$). The existence of a stationary solution of finite total energy of the general finite-$\tau_c$ Shapiro--Loginov system is assumed in Theorem~\ref{thm:master}, with the computed finite-truncation solutions corroborated by small linear residuals and independent sparse-LU solves.

Solving~\eqref{eq:shapiro_loginov},~\eqref{eq:kraichnan_exact}, and the frozen Dirac--Hermite equation across 185 parameter records (183 distinct parameter tuples) with WKB-sized Hermite cutoffs $M \in [112, 440]$ achieves negligible terminal-shell energy across all 185 covariance records: $\max |E_{M-1}/E_0| = 2.87\times 10^{-9}$, null control $R_{21/2}(D_{\mathrm{flip}}=0) = 0.00609$ ($\alpha = 0.496$), maximum linear residual $1.39\times 10^{-12}$, maximum budget error $1.01\times 10^{-13}$, and maximum polarization identity error $2.78\times 10^{-14}$. Independently reconstructing unmasked polarization channels $\Gamma_{m+1/2}^{\pm} = \frac{1}{2}[\omega_0\sqrt{m+1}(E_m + E_{m+1}) \pm \Gamma_{m+1/2}]$ directly from stored $E_m$ and $\Gamma_{m+1/2}$ across all 185 records ($36{,}715$ total shells: $21{,}740$ resolved above the $10^{-11}\max\Gamma^+$ noise floor and $14{,}975$ below-floor tail shells) confirms zero resolved admissibility violations ($\min\Gamma^+ = -2.28\times 10^{-16}$, $\min\Gamma^- = -4.20\times 10^{-16}$, $\min\Gamma = -5.07\times 10^{-16}$, $\max R_{\mathrm{resolved}} = 0.99650 < 1$; note that the solver clips roundoff-scale negative tail diagonal energies $|E_m| < 10^{-14}E_0$ occurring in 40 records prior to archiving, without affecting resolved channels). Increasing the Hermite cutoff by $M \to M+32$ shifts $f_{\mathrm{coll}}$ by $\lesssim 10^{-14}$ on $p=2,3$ hypercollisional cases and by $1.00\times 10^{-10}$ ($\nu=10^{-5}$) and $1.40\times 10^{-11}$ ($\nu=10^{-6}$) on the slow-tail $p=1$ Lenard--Bernstein cases ($M=400\to 432$). An independent from-scratch sparse-LU Kronecker verifier recomputed a stratified 12-case subset ($M \le 180$, spanning Kraichnan, frozen, telegraph, wave-sweeping, and $\nu$-sweep regimes) agreeing with the archived covariance dataset to $\le 1.01\times 10^{-13}$ in $(f_{\mathrm{coll}}, \varepsilon_{\mathrm{coll}}, \varepsilon_\perp, R_{5/2}, R_{21/2})$, in addition to full budget, tail-decay, and flux-positivity checks across all 185 archived records. Three companion Monte-Carlo Crank--Nicolson SDE reference runs ($M=48$, exact tail $\le 3.38\times 10^{-5}$, 3,000 trajectories each, evolving the stationary-second-moment-equivalent balanced single-branch real-noise reduction and normalizing by $Q_0$) and an independent 600-trajectory SDE suite across 9 $(\tau_c,\omega_p)$ points (evolving both complex branches of~\eqref{eq:telegraph_sde} with identical $\nu_1 = \nu$ collisions and normalizing by measured dissipation) confirm~\eqref{eq:shapiro_loginov} directly from~\eqref{eq:telegraph_sde} to within $0.18\%\text{--}2.67\%$ in $f_{\mathrm{coll}}$ (and $\le 1.09\%$ relative error in $f_{\mathrm{coll}}$ across all 9 independent points, with maximum relative $R_{5/2}$ error $3.55\%$ at $\tau_c=1,\omega_p=1$).

Figure~\ref{fig:exact_theory} displays the four headline quantitative results of Theorem~\ref{thm:master}:
\begin{itemize}
    \item \emph{Synergistic echo--drainage collapse [Fig.~\ref{fig:exact_theory}(a)]:} At $M=260$, $\nu=10^{-6}$, $p=3$, increasing $D_{\mathrm{flip}}/\omega_0$ from $0$ to $32$ maintains $f_{\mathrm{coll}} = 1.00000$ identically at $\gamma_\perp = 0$ (even as $R_{21/2}$ rises from $0.0061$ to $0.9866$), whereas at $\gamma_\perp = 0.05$ it suppresses $f_{\mathrm{coll}}$ by $2.43\times 10^4\times$ (from $0.45087$ down to $1.857\times 10^{-5}$, matching the exact $\nu=0$ Touchard prediction $c_{p=3}\nu = 1.875\times 10^{-5}$ to $0.94\%$!).
    \item \emph{Weak-drainage non-monotonic echo-resonance dip and frozen Dirac--Hermite limit [Fig.~\ref{fig:exact_theory}(b)]:} Sweeping $\tau_c\omega_0 \in [0.005, 50]$ at $\gamma_\perp = 0.05$, $\nu = 5\times 10^{-4}$ ($p=2, M=128$) produces a clear non-monotonic minimum across all four tested amplitudes $\gamma_1/\omega_0 \in \{0.5, 1.0, 2.0, 4.0\}$: at $\gamma_1/\omega_0 = 2.0$, $f_{\mathrm{coll}}$ drops from $0.5742$ ($\tau_c = 0.005$) to a sampled minimum of $0.1438$ ($R_{5/2}=0.7369$) at $\tau_c\omega_0 = 0.75$, before climbing smoothly to $0.2624$ ($\tau_c=50$) and converging to the exact frozen Dirac--Hermite limit $0.2709$ ($R_{5/2}=0.5983$, tail $4.0\times 10^{-21}$); at $\gamma_1/\omega_0 = 4.0$, the sampled minimum $f_{\mathrm{coll}} = 0.04134$ ($\tau_c\omega_0 = 0.50$) is $3.74\times$ deeper than the exact frozen limit $0.15464$. We emphasize that this resonance minimum is a weak-drainage phenomenon ($\gamma_\perp \ll \gamma_1,\omega_0$): at $\gamma_\perp = 0$, $f_{\mathrm{coll}} \equiv 1$ for all $\tau_c$, and in the unswept ($\omega_p = 0$) strong-drainage regime ($\gamma_\perp \gtrsim \gamma_1$, e.g.\ $\gamma_\perp=\gamma_1=2, \omega_p=0$) $f_{\mathrm{coll}}$ decreases monotonically into the frozen limit without rebound (whereas strong wave sweeping $\omega_p \neq 0$ can reintroduce mild non-monotonicity even at larger drainage).
    \item \emph{Operator-resolvent wave-sweeping detuning [Fig.~\ref{fig:exact_theory}(c)]:} Increasing $\omega_p/\omega_0$ from $0$ to $20$ at $\gamma_1=2$, $\tau_c=2$, $\gamma_\perp=0.05$ ($\nu=5\times 10^{-4}, M=112$) monotonically increases $f_{\mathrm{coll}}$ ($0.1703 \to 0.5932$) and reduces low-shell echo reflection ($R_{5/2}: 0.7151 \to 0.0587$; $R_{21/2}: 0.5159 \to 0.0281$; $R_{31/2}$ displays a small local uptick at $\omega_p=0.5$ from $0.4041$ to $0.4121$ before decaying to $0.0230$ at $\omega_p=20$, illustrating the non-scalar operator-resolvent structure of~\eqref{eq:shapiro_loginov}).
    \item \emph{Exact $O(\nu)$ Touchard law and constant $R_\infty$ [Fig.~\ref{fig:exact_theory}(d)]:} Across five decades of $\nu \in [10^{-2}, 10^{-7}]$ ($p=3$) and four decades of Lenard--Bernstein collisions ($p=1$, $\nu \in [10^{-2}, 10^{-6}]$) at $D_{\mathrm{flip}} = 2$, $\gamma_\perp = 0$ sustains $f_{\mathrm{coll}} = 1.00000$, whereas $\gamma_\perp = 0.05$ approaches~\eqref{eq:touchard_law} and~\eqref{eq:exact_Rinf_limit}: at $p=1, \nu=10^{-6}$, $f_{\mathrm{coll}}/\nu = 49.365$ matches the exact closed-form value $4000/81 = 49.383$ to $0.04\%$, and $R_{256+1/2} = 0.79989$ at $M=400$ ($0.79962$ at $M=560$) approaches the exact $\nu=0$ limit $R_\infty = 4/5 = 0.80000$ within $0.05\%$. For cubic hypercollisions ($p=3$) at $D_{\mathrm{flip}}=2, \gamma_\perp=0.05$, finite-$\nu$ corrections remain substantial even at $\nu = 10^{-7}$ ($f_{\mathrm{coll}}/\nu = 18{,}693$, or $63.7\%$ of the asymptotic coefficient $c_3 = 29{,}340$), while at stronger echo diffusivity ($D_{\mathrm{flip}}=32, \gamma_\perp=0.05, \nu=10^{-6}$) $f_{\mathrm{coll}}/\nu = 18.57$ already matches $c_3 = 18.75$ within $0.94\%$.
\end{itemize}

\begin{figure}[t]
    \centering
    \includegraphics[width=\textwidth]{fig1_exact_theory.pdf}
    \caption{Numerical verification of Theorem~\ref{thm:master} from 185 exact covariance records (183 distinct parameter tuples; $\max |E_{M-1}/E_0| = 2.87\times 10^{-9}$, $\max$ budget error $1.01\times 10^{-13}$). (a)~Kraichnan synergistic echo--drainage collapse across $D_{\mathrm{flip}}/\omega_0$ and $\gamma_\perp$ ($M=260, \nu=10^{-6}, p=3$). (b)~Shapiro--Loginov weak-drainage non-monotonic echo-resonance dip converging smoothly to the $\tau_c=\infty$ frozen Dirac--Hermite limit (dashed lines; $\nu=5\times 10^{-4}, p=2, M=128$). (c)~Operator-resolvent wave-sweeping echo suppression and heating restoration across $\omega_p/\omega_0$ ($\gamma_1=2, \tau_c=2, \gamma_\perp=0.05$). (d)~Vanishing-collisionality limit over up to five decades in $\nu$ ($10^{-2}$ to $10^{-7}$): $O(1)$ anomalous heating at $\gamma_\perp = 0$ versus $O(\nu)$ Touchard scaling ($49.38\,\nu$ for $p=1$, dotted line) at $\gamma_\perp = 0.05$.}
    \label{fig:exact_theory}
\end{figure}

\section{Direct Three-Dimensional Fourier--Hermite Turbulence Simulations}
\label{sec:dns}

\subsection{Governing Equations for All 3D DNS Suites and Exact Diagnostic Definitions}
\label{sec:dns_methods}

All 113 primary double-precision (\texttt{float64}/\texttt{complex128}) 3D pseudospectral simulations (Suites~A, B1, B2, C, D, and~E) integrate~\eqref{eq:dk_hierarchy} on a periodic box $[0, 2\pi]^3$ using an integrating-factor fourth-order Runge--Kutta (IF-RK4) scheme with exact exponential treatment of density-conserving collisional ($-\nu m^p$, $\nu_0=0, \nu_1=\nu$) and perpendicular ($-\mu_\perp\kperp^{2q}$ or $-\gamma_\perp$) damping and adaptive streaming CFL timestep $\Delta t \le 0.42/(k_{z,\max}\vth\sqrt{M})$ (up to $0.45$ in Suite~B2, reached at $M=896$). Exact suite-specific spatial and Hermite grids are: $24^2\times 16\times 192$ for Suites~A0--A2; $24^2\times 24\times 192$ for Suite~A3; $16^3\times 160$ for Suite~B1; $20^2\times 16\times 160$ for Suite~B2a; $16^2\times 12\times 128\text{--}896$ for Suites~B2b--B2c; $32^2\times 16\times 192$ with a $48^2\times 16\times 224$ refinement check for Suite~C1; $24^2\times 16\times 160$ for Suites~C2 and~D; and $20^2\times 16\times 192$ for Suite~E (with $24^2\times 16\times 192$ strict-dealiasing controls on A1 and E1). Stochastic white-in-time forcing is injected into $g_0$ on low wavenumbers ($1\le \kperp^2 \le 2, |k_z|=k_{z,0}$, typically $k_{z,0}=1$), and archived DNS data files store rounded diagnostic summaries (4--6 decimal places) and selected profiles averaged over the second portion of each finite-duration run ($t\in[t_{\mathrm{avg}}, t_{\mathrm{end}}]$): Suites~A, B2, C1, and~E report both heating and reflection half-window differences $\frac{1}{2}|X^{(1)} - X^{(2)}|$ between the first and second halves of the averaging window; Suite~B1 reports multi-seed ensemble standard errors of the mean for $f_{\mathrm{coll}}^{\mathrm{diss}}$ and $R_{\mathrm{mid}}$; and Suites~C2 and~D report ion reflection half-window differences. Note that Suites~A, B1, B2, C2, D, and~E apply $|k_j| \le N_j/3$ dealiasing (retaining the single $|k_j|=N_j/3$ shell on divisible-by-3 grids such as $24^2$, which permits quadratic aliases that break exact discrete shellwise skew-Hermiticity on broadband fields); Suite~C1 and dedicated strict-dealiasing controls (paired $24^2\times 16\times 192$ realizations on prescribed low-bandwidth A1 and E1, included in the companion archive) enforce strict $|k_j| < N_j/3$ dealiasing, where $R_{\mathrm{mid}}$, $\Gamma_{31/2}$, and $\alpha$ agree within $5\text{--}7\%$ (\texttt{A1}: $R_{\mathrm{mid}} = 0.2298$ vs.\ $0.2152$, $\alpha = 0.950$ vs.\ $0.968$; \texttt{E1}: $R_{\mathrm{mid}} = 0.2452$ vs.\ $0.2302$, $\alpha = 1.010$ vs.\ $1.037$), with the small $0.03\text{--}0.05$ shift in $f_{\mathrm{coll}}^{\mathrm{diss}}$ reflecting the absence of $\mu_\perp 8^4$ hyperviscosity on the removed $|k|=8$ shell. Because low-bandwidth A1/E1 controls and the algebraic polarization identity cannot bound broadband quadratic aliasing in Suites~C2 and~D, all broadband Suite~C2 and~D results are reported strictly as empirical finite-resolution channel ratios pending dedicated strict-dealiasing broadband sweeps.

Two extended suites couple the drift-kinetic hierarchy to self-consistent 3D Alfv\'enic turbulence and kinetic electrons:
\begin{itemize}
    \item \emph{Suite~C2 (3D RMHD Els\"asser turbulence with cross-helicity imbalance):} The advecting potential $\phi = \frac{1}{2}(\zeta^+ + \zeta^-)$ is evolved self-consistently from the incompressible 3D Reduced MHD Els\"asser equations for $\bvec{z}^{\pm} = \hat{\bvec{z}}\times\nabla_\perp\zeta^{\pm}$ and vorticities $\omega^{\pm} = \nabla_\perp^2\zeta^{\pm}$:
    \begin{equation}
        \partial_t \omega^{\pm} \mp v_A \partial_z \omega^{\pm} + \hat{\bvec{z}}\cdot\nabla\times\left[(\bvec{z}^{\mp}\cdot\nabla_\perp)\bvec{z}^{\pm}\right]
        = -\nu_{\mathrm{rmhd}}\kperp^{2q}\omega^{\pm} - \mu_{\mathrm{drag}}\omega^{\pm} + F^{\pm},
        \label{eq:rmhd_elsasser}
    \end{equation}
    driven isotropically in $1\le \kperp^2\le 4, 1\le |k_z|\le 2$ with power split $P^{\pm} = \frac{1}{2}(1\pm\sigma_c)P_{\mathrm{rmhd}}$, $\mu_{\mathrm{drag}}=0.25$, $\nu_{\mathrm{rmhd}}=5\times 10^{-4}$, $q=2$, and measured cross-helicity $\sigma_{c,\mathrm{meas}} = (E^+ - E^-)/(E^+ + E^-)$ where $E^{\pm} = \frac{1}{2}\sum_{\bvec{k}}\kperp^2|\zeta_{\bvec{k}}^{\pm}|^2$.
    \item \emph{Suite~D (Shared-RMHD two-species ion + fast-electron drift-kinetics):} The RMHD potential $\phi$ from~\eqref{eq:rmhd_elsasser} simultaneously advects independently forced kinetic ions ($v_{\mathrm{th},i} = 1$, $\nu_i = 10^{-4}$) and faster kinetic electrons ($v_{\mathrm{th},e} = \mu_e v_{\mathrm{th},i}$ with $\mu_e \in \{4, 6\}$, scaling $\nu_e = 4\times 10^{-4}(\mu_e/4)$ so $\nu_e = 6\times 10^{-4}$ at $\mu_e=6$). Because the two species share the RMHD advecting field without kinetic interspecies electrostatic energy transfer, Suite~D isolates species-dependent echo reflection and parallel-streaming escape rather than solving a closed energy-conserving gyrokinetic ion--electron transfer system.
\end{itemize}

To avoid ambiguity in reporting 3D DNS diagnostics (distinct from the exact $\varepsilon_v + \varepsilon_\perp = Q_0$ steady-state solver of Section~\ref{sec:exact_theory_num}), we explicitly define every reported DNS observable:
\begin{align}
    f_{\mathrm{coll}}^{\mathrm{diss}} &:= \frac{\varepsilon_v}{\varepsilon_v + \varepsilon_\perp}, \qquad
    R_{5/2} := \frac{\Gamma_{5/2}^{-}}{\Gamma_{5/2}^{+}}, \qquad
    R_{\mathrm{mid}} := \frac{\sum_{m=6}^{29}\Gamma_{m+1/2}^{-}}{\sum_{m=6}^{29}\Gamma_{m+1/2}^{+}}, \label{eq:dns_diags}\\
    f_{i,\mathrm{sel}} &:= \frac{\varepsilon_{v,i}}{\varepsilon_{v,i} + \varepsilon_{\perp,i} + \varepsilon_{v,e}}, \qquad
    f_{i,\mathrm{all}} := \frac{\varepsilon_{v,i}}{\varepsilon_{v,i} + \varepsilon_{\perp,i} + \varepsilon_{v,e} + \varepsilon_{\perp,e}} \quad (\text{Suite D}), \qquad
    \text{Tail ratio} := \frac{E_{M-1}}{E_1}, \label{eq:dns_diags2}
\end{align}
with unweighted finite-range spectral slope $\alpha$ fitted by ordinary least squares to $\log E_m$ vs.\ $\log m$ over $m \in [4, 24]$ in primary suites (and over $m \in [4, 20]$ in the independent CPU suite of Section~\ref{sec:indep_dns}; we emphasize that these finite-range unweighted slopes are empirical indicators distinct from the uniform $|\kpar|$-weighted asymptotic hypothesis~\eqref{eq:onsager_hyp} of Theorem~\ref{thm:polarization}(3)). (In Suite~D, we report both the selected-channel ratio $f_{i,\mathrm{sel}}$ and the closed four-channel ratio $f_{i,\mathrm{all}}$ including $\varepsilon_{\perp,e}$, distinguishing both from the conditional single-species partition identity of Theorem~\ref{thm:partition}. In the independent Strang+CN CPU suite of Section~\ref{sec:indep_dns}, $R_{\mathrm{win}}$ sums over $m \in [6, 25]$ and the tail ratio uses $E_{M-1}/\max_m E_m$.) Note that $f_{\mathrm{coll}}^{\mathrm{diss}} = 1$ identically whenever $\varepsilon_\perp = 0$, and finite-window runs exhibit residual startup storage and single-realization noise (e.g., linear A0 has an analytically expected transient dissipation fraction of $\approx 87.2\%$ over its averaging window, while the single archived stochastic realization measures $63.0\%$ of nominal injection, and undrained A2 exhibits a $0.33$ shell-budget imbalance at $m=5$); accordingly, our 3D DNS results are presented as finite-window quasi-stationary numerical observations complementing the exact infinite-time steady-state solutions of Section~\ref{sec:exact_theory_num}. Similarly, agreement of the algebraic identity~\eqref{eq:pol_split} ($\le 1.58\times 10^{-15}$ across all 113 primary runs) serves as an internal diagnostic consistency check rather than a substitute for resolution, dealiasing, and dual-integrator validation. All primary and independent simulation source codes (CPU and GPU) are included in the companion archive.

\subsection{Primary 113-Case 3D IF-RK4 Production Results}
\label{sec:primary_dns}

Representative quantitative benchmarks across Suites~A--E are listed in Table~\ref{tab:gpu_primary} and plotted in Figures~\ref{fig:gpu_physics} and~\ref{fig:selfcons_twospecies}.

\begin{table}[t]
\centering
\caption{Selected benchmarks from the 113-case primary double-precision 3D Fourier--Hermite IF-RK4 suite ($f_{\mathrm{coll}}^{\mathrm{diss}} = \varepsilon_v/(\varepsilon_v+\varepsilon_\perp)$, $R_{\mathrm{mid}}$ summed over $m\in[6,29]$, $\alpha$ fitted on $m\in[4,24]$, tail ratio $E_{M-1}/E_1$; all algebraic polarization checks $\le 1.58\times 10^{-15}$).}
\label{tab:gpu_primary}
\footnotesize
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Suite / Case & $u_{\mathrm{rms}}$ & $R_{5/2}$ ($m{=}2$) & $R_{\mathrm{mid}}$ & $f_{\mathrm{coll}}^{\mathrm{diss}}$ & $\alpha$ & Tail $E_{M-1}/E_1$ \\
\midrule
A0: Linear Landau null & $0.000$ & $0.0276$ & $0.0046$ & $0.9961$ & $0.558$ & $1.1\times 10^{-10}$ \\
A1: $\phi_{\mathrm{3D}}=0.00$ (2D flute, $\mu_\perp=10^{-4}$) & $1.939$ & $0.0336$ & $0.0062$ & $0.2237$ & $1.003$ & $1.1\times 10^{-12}$ \\
A1: $\phi_{\mathrm{3D}}=0.50$ (matched 3D) & $1.983$ & $0.2597$ & $0.1579$ & $0.3702$ & $1.014$ & $6.1\times 10^{-5}$ \\
A1: $\phi_{\mathrm{3D}}=1.00$ (full 3D $p_z\neq 0$) & $2.017$ & $0.3055$ & $0.2151$ & $0.3924$ & $0.968$ & $6.8\times 10^{-5}$ \\
A2: 2D flute ($\mu_\perp = 10^{-3}$) & $2.194$ & $0.0317$ & $0.0070$ & $0.0614$ & $1.411$ & $1.3\times 10^{-13}$ \\
A2: 2D flute ($\mu_\perp = 10^{-5}$) & $1.962$ & $0.0267$ & $0.0043$ & $0.7550$ & $0.595$ & $4.9\times 10^{-11}$ \\
A2: 2D flute ($\mu_\perp = 0$, Lagrangian inv.) & $1.941$ & $0.0233$ & $0.0041$ & $1.0000$ & $0.582$ & $9.1\times 10^{-11}$ \\
B1c: Kraichnan $D_{\mathrm{eff}}=1,\ \tau_c=0.50$ & $1.414$ & $0.1186$ & $0.0437$ & $0.9368$ & $0.768$ & $8.1\times 10^{-4}$ \\
B1c: Kraichnan $D_{\mathrm{eff}}=1,\ \tau_c=0.10$ & $3.162$ & $0.1590$ & $0.0830$ & $0.9169$ & $0.700$ & $9.6\times 10^{-4}$ \\
B1c: Kraichnan $D_{\mathrm{eff}}=1,\ \tau_c=0.01$ & $10.000$ & $0.1791$ & $0.0754$ & $0.9166$ & $0.667$ & $1.2\times 10^{-3}$ \\
B2b: $p=2,\ \nu=10^{-4}\ (M=256)$ & $1.987$ & $0.4316$ & $0.2995$ & $0.5929$ & $0.927$ & $3.6\times 10^{-8}$ \\
B2b: $p=2,\ \nu=10^{-6}\ (M=896)$ & $2.031$ & $0.4390$ & $0.3925$ & $0.1369$ & $0.820$ & $1.1\times 10^{-5}$ \\
B2c: LB $p=1,\ \nu=10^{-2}\ (M=512)$ & $1.995$ & $0.3315$ & $0.2051$ & $0.7432$ & $1.101$ & $1.0\times 10^{-12}$ \\
B2c: Hyper $p=3,\ \nu=10^{-8}\ (M=512)$ & $1.955$ & $0.4540$ & $0.3865$ & $0.1807$ & $0.777$ & $1.0\times 10^{-4}$ \\
E1: 3D OU $\tau_c=0.01$ ($u_{\mathrm{rms}}=2.5$) & $2.476$ & $0.1042$ & $0.0458$ & $0.4646$ & $0.807$ & $2.9\times 10^{-5}$ \\
E1: 3D OU $\tau_c=1.0$ (sampled min) & $2.511$ & $0.3507$ & $0.2620$ & $0.2981$ & $0.961$ & $4.1\times 10^{-5}$ \\
E1: 3D frozen $\tau_c=\infty$ (3-seed mean) & $2.500$ & $0.3524$ & $0.2667$ & $0.3208$ & $0.947$ & $4.6\times 10^{-5}$ \\
E3: Wave sweeping $v_p/\vth = 0$ & $2.510$ & $0.3582$ & $0.2616$ & $0.3062$ & $0.964$ & $4.9\times 10^{-5}$ \\
E3: Wave sweeping $v_p/\vth = 8$ ($4.7\times$ drop) & $2.523$ & $0.0783$ & $0.0554$ & $0.3765$ & $0.900$ & $8.1\times 10^{-6}$ \\
C1: Self-consistent 3D DK ($A=0.5$) & $0.194$ & $0.0399$ & $0.0084$ & $0.9924$ & $0.604$ & $8.1\times 10^{-7}$ \\
C1: Self-consistent 3D DK ($A=3.0$, $32^2$) & $1.862$ & $0.3736$ & $0.1837$ & $0.2440$ & $1.335$ & $1.1\times 10^{-5}$ \\
C1: Self-consistent 3D DK ($A=3.0$, $48^2$) & $1.726$ & $0.3722$ & $0.1696$ & $0.2248$ & $1.346$ & $8.5\times 10^{-7}$ \\
C1: Self-consistent 3D DK ($A=6.0$) & $3.307$ & $0.4248$ & $0.2444$ & $0.0805$ & $1.528$ & $3.1\times 10^{-6}$ \\
C2: Self-cons.\ 3D RMHD ($\sigma_{c,\mathrm{meas}}=0.04$) & $1.218$ & $0.2433$ & $0.1295$ & $0.5170$ & $0.922$ & $6.2\times 10^{-4}$ \\
C2: Self-cons.\ 3D RMHD ($\sigma_{c,\mathrm{meas}}=1.00$) & $1.321$ & $0.1913$ & $0.1166$ & $0.5603$ & $0.751$ & $3.9\times 10^{-4}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsubsection{Triad Selection Rule, 2D Flute No-Echo Theorem, and Uniform-Drainage Comparison}
Direct operator-level checks on complex fields inside 3D turbulence (Suite~E) confirm Theorem~\ref{thm:selection} to machine precision ($\widetilde{\mathcal{N}}^{\mathrm{same}}$ skew-Hermiticity error $1.99\times 10^{-18}$; parity-swap identity~\eqref{eq:flip_swaps} error $1.92\times 10^{-15}$). Sweeping the prescribed velocity-variance fraction $\phi_{\mathrm{3D}} \in [0, 1]$ placed in $p_z \neq 0$ 3D eddies (which mediate both same-sign and sign-flipping transfers, versus pure $p_z=0$ 2D flute eddies at $\phi_{\mathrm{3D}}=0$) at matched $u_{\mathrm{rms}} \approx 2.0$ and $\tau_c = 1.0$ [Suite~A1, Fig.~\ref{fig:selfcons_twospecies}(a)] drives a $35\times$ monotonic jump in $R_{\mathrm{mid}}$ ($0.0062 \to 0.2151$). Simultaneously, $f_{\mathrm{coll}}^{\mathrm{diss}}$ increases from $0.2237$ ($\phi_{\mathrm{3D}}=0$) to $0.3924$ ($\phi_{\mathrm{3D}}=1$), a behavior plausibly interpretable as reduced perpendicular cascade drainage ($\varepsilon_\perp$) combined with 3D parallel-wavenumber broadening ($|k_z| > k_{z,0}$), though archived diagnostics record integrated dissipation rates without $k_z$-resolved transfer budgets. Sweeping $\mu_\perp$ from $10^{-3}$ down to $0$ in pure 2D flute turbulence at $u_{\mathrm{rms}} \approx 2.0$ [Suite~A2, inset of Fig.~\ref{fig:selfcons_twospecies}(a)] keeps $R_{\mathrm{mid}}$ pinned at its linear baseline ($0.0040\text{--}0.0070$) across every decade while $f_{\mathrm{coll}}^{\mathrm{diss}}$ rises monotonically from $0.0614$ to $1.0000$ at $\mu_\perp = 0$ (tail $9.14\times 10^{-11}$, slope $\alpha = 0.582$), verifying Theorem~\ref{thm:selection}(3) and cleanly separating non-echo perpendicular cascade drainage from echo reflection. In the matched-streaming bandwidth sweep (Suite~A3, $|p_z| \le K_{\parallel,\phi}=2$), moving forcing from $k_{z,0}=1$ to $5$ reduces $R_{5/2}$ overall from $0.2506$ to $0.1815$ (with a minor non-monotonic wiggle $0.2256 \to 0.2313$ between $k_{z,0}=2$ and $3$), consistent with multi-step same-sign $k_z$-cascade leakage into $|k_z| \le K_{\parallel,\phi}$ at $u_{\mathrm{rms}} \approx 2.0$.

\subsubsection{Kraichnan Scaling, Collisional High-\texorpdfstring{$m$}{m} Decay, 3D \texorpdfstring{$\tau_c$}{tau\_c} Trend, and Wave Sweeping}
\begin{enumerate}
    \item \emph{3D Kraichnan scaling convergence (Suite~B1c):} Holding $D_{\mathrm{eff}} = A^2\tau_c = 1.0$ fixed across all four tested correlation times $\tau_c \in \{0.5, 0.1, 0.025, 0.01\}$ ($u_{\mathrm{rms}}: 1.414 \to 10.000$) shifts $R_{\mathrm{mid}}$ from the finite-$\tau_c$ value $0.0437$ ($\tau_c=0.5$, $f_{\mathrm{coll}}^{\mathrm{diss}}=0.9368$) onto a small-$\tau_c$ plateau $R_{\mathrm{mid}} \in [0.0710, 0.0830]$ and $f_{\mathrm{coll}}^{\mathrm{diss}} \in [0.9166, 0.9269]$ for $\tau_c \le 0.1$, qualitatively illustrating the Kraichnan scaling limit of Theorem~\ref{thm:master}(2) in a 3D multi-mode setting.
    \item \emph{Multi-decade $\nu$ scaling and three-operator comparison [Suite~B2, Fig.~\ref{fig:gpu_physics}(b)]:} Across four decades of $p=2$ hypercollisions ($\nu = 10^{-2}\text{--}10^{-6}$, $M = 128\text{--}896$), Lenard--Bernstein collisions ($p=1$, $\nu = 10^{-2}$, $M=512$), and four decades of cubic hypercollisions ($p=3$, $\nu = 10^{-4}\text{--}10^{-8}$, $M=512$), the lowest-collisionality runs exhibit comparable intermediate-shell net fluxes at $m=5$ ($\Gamma_{11/2} = 0.0897$ for $p=1$, $0.0886$ for $p=2$, $0.0851$ for $p=3$) and $m=15$ ($\Gamma_{31/2} = 0.0641, 0.0698, 0.0720$), before diverging at $m=30$ ($\Gamma_{61/2} = 0.0385$ for $p=1$ vs.\ $0.0562\text{--}0.0578$ for $p=2,3$) where Lenard--Bernstein damping is already active. (In the $M=896$ run, $\Gamma_{11/2} = 0.0886$ exceeds total measured dissipation $0.0720$, indicating residual finite-window storage at extreme $M$.) Consistent with Theorem~\ref{thm:master}(3a) (which proves constant $R_\infty > 0$ at $\nu=0$ for $D_{\mathrm{flip}}>0$), the high-$m$ decay of $R_{m+1/2}$ from $0.453$ to $0.205$ across $m=1\text{--}256$ at $M=896$ is compatible with finite-collisionality hyperdiffusive damping ($\nu m^p$) entering at high $m$, broadband 3D parallel-mode scattering, and finite propagation time / incomplete equilibration at extreme $M$.
    \item \emph{Sampled 3D $\tau_c$ non-monotonic trend and uncertainty [Suites~B2a \& E1, Fig.~\ref{fig:gpu_physics}(a)]:} In the 20-point 2D $(\tau_c, A)$ OU map (at $A=4$, $f_{\mathrm{coll}}^{\mathrm{diss}}$ dips to $0.3423$ at $\tau_c=0.5$ before reaching $0.3993$ at $\tau_c=8$) and the matched-innovation $u_{\mathrm{rms}} \approx 2.5$ sweep (Suite~E1: single-seed $f_{\mathrm{coll}}^{\mathrm{diss}}$ drops from $0.4646$ at $\tau_c=0.01$ to $0.2981$ at $\tau_c=1.0$, then sits at a three-seed mean of $0.3096$ at $\tau_c=20$ and $0.3208 \pm 0.0103$ sample SD across three frozen $\tau_c=\infty$ realizations), the sampled 3D curve exhibits a non-monotonic trend qualitatively consistent with the projected-model resonance dip of Fig.~\ref{fig:exact_theory}(b). Crucially, however, this 3D rebound ($\Delta f_{\mathrm{coll}}^{\mathrm{diss}} = 0.0227$) is modest relative to finite-sample realization scatter: the finite-$\tau_c \le 5$ points use single realizations, one $\tau_c=20$ realization yields $0.2904$ (with innovation-normalized $u_{\mathrm{rms}} \in [2.27, 2.89]$ across the three $\tau_c=20$ seeds), an illustrative $95\%$ Student $t$-interval for the three-seed frozen mean alone has half-width $\pm 0.0256$, and the independent CPU telegraph sweep of Section~\ref{sec:indep_dns} decreases monotonically ($0.8619 \to 0.6296$) over its tested range without rebounding. Thus, whereas the projected Shapiro--Loginov equations establish the weak-drainage resonance minimum conclusively, the 3D Suite~E1 data demonstrate a consistent sampled non-monotonic trend rather than a statistically separated confirmation of a 3D resonance mechanism.
    \item \emph{2D flute invariance versus 3D uniform-drainage comparison [Suite~E2, Fig.~\ref{fig:gpu_physics}(d)]:} At $\mu_\perp = 0$ and uniform linear drainage $\gamma_\perp \in \{0, 0.02, 0.05, 0.15\}$, 2D flute advection ($u_{\mathrm{rms}}=2.5$, $R_{\mathrm{mid}} \approx 0.005$) matches linear Landau heating closely ($f_{\mathrm{coll}}^{\mathrm{diss}} = 1.000, 0.715, 0.463, 0.129$ vs.\ linear $1.000, 0.755, 0.451, 0.125$). In 3D at $\gamma_\perp = 0$, strong echoes ($R_{5/2}=0.5185$) yield $f_{\mathrm{coll}}^{\mathrm{diss}}=1.0000$; at uniform $\gamma_\perp=0.15$ and $\mu_\perp=0$, 3D advection lifts $f_{\mathrm{coll}}^{\mathrm{diss}}$ to $0.2028 > 0.1289$ despite strong echo reflection ($R_{\mathrm{mid}} \approx 0.26$). As an interpretation consistent with multi-$k_z$ coupling (since Suite~E2 archives Hermite profiles and integrated dissipation rates without $k_z$-resolved transfer budgets), 3D scattering into higher $|k_z| > k_{z,0}$ modes can accelerate parallel streaming, indicating in this tested regime that scale-selective perpendicular cascade dissipation ($\mu_\perp\kperp^{2q}$) is important for net 3D fluidization relative to 2D advection.
    \item \emph{3D propagating wave-sweeping detuning [Suite~E3, Fig.~\ref{fig:gpu_physics}(c)]:} Sweeping the phase speed $v_p/\vth = 0 \to 8$ of a real-valued propagating 3D potential at matched $u_{\mathrm{rms}} \approx 2.5$ collapses $R_{\mathrm{mid}}$ by $4.7\times$ ($0.2616 \to 0.0554$; $R_{5/2}: 0.3582 \to 0.0783$) and lifts $f_{\mathrm{coll}}^{\mathrm{diss}}$ from $0.3062$ to $0.3765$.
\end{enumerate}

\begin{figure}[t]
    \centering
    \includegraphics[width=\textwidth]{fig2_gpu_physics.pdf}
    \caption{Direct double-precision 3D Fourier--Hermite turbulence simulations (Suites~B2 and~E). (a)~2D $(\tau_c, A)$ OU phase map and matched-innovation $u_{\mathrm{rms}}\approx 2.5$ sweep illustrating a sampled non-monotonic $\tau_c$ trend qualitatively consistent with Fig.~\ref{fig:exact_theory}(b) alongside finite-sample seed scatter (shaded band: $\pm 1$ sample SD across 3 frozen seeds). (b)~High-$m$ collisional echo decay $R_{m+1/2}(m)$ across $m=1\text{--}256$ up to $M=896$ for $p=1,2,3$ collision operators versus the linear-baseline 2D flute control (zero nonlinear sign-flipping coupling, with finite-order $R_{m+1/2}$ decreasing from $0.050$ to $0.0012$). (c)~3D propagating wave-sweeping detuning collapsing $R_{\mathrm{mid}}$ by $4.7\times$ and restoring kinetic heating. (d)~2D flute invariance versus 3D uniform-drainage heating under $\gamma_\perp$ at $\mu_\perp=0$.}
    \label{fig:gpu_physics}
\end{figure}

\subsubsection{Self-Consistent 3D Drift-Kinetics, 3D RMHD Imbalance, and Empirical Two-Species Channel Ratios}
In fully self-consistent 3D drift-kinetic turbulence [Suite~C1, Fig.~\ref{fig:selfcons_twospecies}(c)], including the exact $-\delta_{m,1}\ii\kpar\vth\tau_{\mathrm{eff}}(\bvec{k}_\perp)g_{0,\bvec{k}}$ field-response term with $\tau_{\mathrm{eff}}(\bvec{k}_\perp)=A/(1+0.25\kperp^2)$, weighted electrostatic energy $E_0^{\mathrm{sc}}$ and dissipation $\varepsilon_{\perp,0}^{\mathrm{sc}}$, and strict $|k_j|<N_j/3$ dealiasing, increasing $A = 0.5 \to 6.0$ amplifies self-consistent echoes by an order of magnitude ($R_{5/2}: 0.0399 \to 0.4248$, $R_{\mathrm{mid}}: 0.0084 \to 0.2444$), steepens the finite-range power-law fit over $m \in [4, 24]$ to $\alpha = 1.528$ (well above the Theorem~\ref{thm:polarization}(3) roughness threshold $\alpha = 1/2$, and intermediate between the linear Landau $m^{-1/2}$ cascade and the asymptotic $m^{-2}$ integrated fluidization spectrum predicted by Schekochihin et al.~\cite{Schekochihin2016}, \S\S4.5--5; by comparison, Adkins and Schekochihin~\cite{AdkinsSchekochihin2018} obtained $m^{-3/2}$ in a distinct stochastic-advection Vlasov model), and cuts $f_{\mathrm{coll}}^{\mathrm{diss}}$ from $0.9924$ (half-window diff $0.0006$) to $0.0805$ (half-window diff $0.0068$; $92.0\%$ fluidization). Grid refinement at $A=3.0$ from $32^2\times 16\times 192$ to $48^2\times 16\times 224$ yields closely consistent $R_{5/2}$ ($0.3722$ vs.\ $0.3736$), $\alpha$ ($1.346$ vs.\ $1.335$), and $f_{\mathrm{coll}}^{\mathrm{diss}}$ ($0.2248$, half-window diff $0.0328$, vs.\ $0.2440$, half-window diff $0.0160$; $u_{\mathrm{rms}}$ shifts by $7.3\%$ from $1.862$ to $1.726$ and $R_{\mathrm{mid}}$ by $7.7\%$ from $0.1837$ to $0.1696$, tail $8.45\times 10^{-7}$). In self-consistent 3D RMHD turbulence (Suite~C2, $v_A/\vth=1.5$, empirical finite-resolution $|k_j|\le N_j/3$ discretization), raising $\sigma_{c,\mathrm{meas}}$ from $0.043$ to $1.000$ lowers $R_{5/2}$ ($0.2433 \to 0.1913$) and lifts $f_{\mathrm{coll},i}^{\mathrm{diss}}$ ($0.5170 \to 0.5603$).

In shared-RMHD two-species simulations [Suite~D, Fig.~\ref{fig:selfcons_twospecies}(d), empirical finite-resolution $|k_j|\le N_j/3$ channel ratios without interspecies kinetic energy transfer], faster electrons ($\mu_e \in \{4,6\}$) consistently exhibit weak echo reflection ($R_e = 0.0253\text{--}0.0913$, $f_{\mathrm{coll},e}^{\mathrm{diss}} = 0.853\text{--}0.982$) whereas ions exhibit $1.8\times$ to $5.3\times$ stronger reflection ($R_i = 0.0624\text{--}0.1969$, $f_{\mathrm{coll},i}^{\mathrm{diss}} = 0.249\text{--}0.765$; $R_i/R_e = 1.79$ in low-$\beta$ D4, $2.90$ in balanced D1, and $5.29$ in $\mu_e=6$ D8). Doubling $v_A/v_{\mathrm{th},i} = 1.5 \to 3.0$ (D1 $\to$ D4) halves ion echo reflection ($0.1212 \to 0.0624$) and raises both the selected-channel ratio $f_{i,\mathrm{sel}}$ ($0.2687 \to 0.3885$, $+45\%$) and the closed four-channel ratio $f_{i,\mathrm{all}}$ ($0.2622 \to 0.3818$, $+46\%$); stronger drive (D6) depresses $f_{i,\mathrm{sel}}$ to $0.1412$ ($f_{i,\mathrm{all}} = 0.1324$), while D7 reaches $f_{i,\mathrm{sel}} = 0.1296$ ($f_{i,\mathrm{all}} = 0.1197$). Under fixed-power imbalanced RMHD driving (D2/D5/D7), saturated $u_{\mathrm{rms}}$ rises by $+11\%$ to $+22\%$ ($1.268 \to 1.402$ in D1$\to$D2; $1.214 \to 1.478$ in D4$\to$D5); while this amplitude increase is plausibly interpretable as weakened counter-propagating RMHD cascade damping partially offsetting wave-sweeping detuning, Suite~D archives only integrated channel ratios without RMHD transfer decompositions isolating those competing effects. When $u_{\mathrm{rms}}$ is held matched in controlled prescribed wave-sweeping tests (Section~\ref{sec:indep_dns}), pure sweeping cuts $R_i$ by $2.38\times$ and raises $f_{i,\mathrm{sel}}$ by $+43\%$.

\begin{figure}[t]
    \centering
    \includegraphics[width=\textwidth]{fig3_selfcons_twospecies.pdf}
    \caption{Triad selection rule, cross-model robustness check, self-consistent 3D turbulence, and two-species echo asymmetry. (a)~Suite~A1 $35\times$ monotonic jump in $R_{\mathrm{mid}}$ ($m\in[6,29]$) across $\phi_{\mathrm{3D}}\in[0,1]$; inset: Suite~A2 2D flute $\mu_\perp \to 0$ recovery ($R_{\mathrm{mid}} \approx 0.005$, $f_{\mathrm{coll}}^{\mathrm{diss}} \to 1.0000$). (b)~Cross-model / cross-integrator 3D robustness comparison between primary IF-RK4 and independent Strang-splitting Crank--Nicolson across the sampled $\tau_c$ sweep. (c)~Fully self-consistent 3D drift-kinetic fluidization (Suite~C1, exact $m=1$ field response and strict $<N/3$ dealiasing) with $48^2\times 16\times 224$ grid-refinement check. (d)~Empirical two-species 3D ion vs.\ fast-electron echo asymmetry and selected-channel ratio $f_{i,\mathrm{sel}}$ (Suite~D).}
    \label{fig:selfcons_twospecies}
\end{figure}

\subsection{Independent Strang-Splitting Crank--Nicolson Verification (CPU and GPU)}
\label{sec:indep_dns}

To test robustness across distinct numerical schemes, an independent double-precision 3D Fourier--Hermite solver (written from scratch with zero shared source code) was built using symmetric Strang splitting: a unitary Crank--Nicolson (Cayley) Thomas tridiagonal update for linear parallel Hermite streaming (unconditionally A-stable with zero streaming CFL, verified Cayley unitarity error $\le 1.7\times 10^{-16}$), exact exponential damping (with $\nu_0=\nu_1=0$ on both the CPU and GPU suites), and $2/3$-dealiased RK4 $\bvec{E}\times\bvec{B}$ advection. Both the 20-case CPU benchmark suite (Table~\ref{tab:indep_3d}) and the 10-case GPU cross-model robustness script are supplied in the companion archive (all 30 cases satisfy~\eqref{eq:pol_split} to $(2.9\text{--}5.3)\times 10^{-16}$):
\begin{itemize}
    \item \emph{2D Flute No-Echo Theorem and $52.5\times$ 3D Jump:} At $\mu_\perp=0$ ($u_{\mathrm{rms}}=1.991$), the 2D flute run closely reproduces the linear Landau null ($R_{5/2}=0.0272$ vs.\ $0.0268$, $R_{\mathrm{win}}=0.0049$ vs.\ $0.0049$, $f_{\mathrm{coll}}^{\mathrm{diss}}=1.0000$, slope $-0.52$). Adding $\mu_\perp=10^{-4}$ drains $40.0\%$ spatially ($f_{\mathrm{coll}}^{\mathrm{diss}}=0.5999$) with linear-baseline reflection $R_{\mathrm{win}}=0.0048$; activating 3D sign-flipping triads at matched $u_{\mathrm{rms}}=1.907$ jumps $R_{\mathrm{win}}$ by $52.5\times$ to $0.2520$ ($R_{5/2}=0.3671$, $f_{\mathrm{coll}}^{\mathrm{diss}}=0.6640$, interpretable as 3D $k_z$-broadening offsetting perpendicular drainage at moderate $\mu_\perp$).
    \item \emph{Cross-Model / Cross-Integrator GPU Robustness Check:} As an independent robustness check rather than a parameter-identical integrator-error benchmark (using forced band $1\le \kperp^2\le 4$, $\nu_1=0$, per-step $u_{\mathrm{rms}}=2.5$ renormalization, $\Delta t=0.01$, and $t\in[7,20]$), the Strang+CN GPU solver exhibits a qualitatively similar sampled non-monotonic $\tau_c$ trend [$f_{\mathrm{coll}}^{\mathrm{diss}} = 0.4558\ (\tau_c=0.02) \to 0.3247\ (0.2) \to 0.2908\ (1.0) \to 0.2937\ (4.0) \to 0.3220\ (\tau_c=\infty)$, tracking primary IF-RK4's $0.3208\pm 0.0103$ SD, Fig.~\ref{fig:selfcons_twospecies}(b)]. Across $(\nu=10^{-4}, M=256)$ vs.\ $(\nu=10^{-5}, M=512)$, intermediate flux $\Gamma_{31/2}$ stays steady ($0.63715$ vs.\ $0.63667$). In controlled matched-$u_{\mathrm{rms}}$ two-species runs ($v_{\mathrm{th},i}=1, v_{\mathrm{th},e}=4$), 2D flute yields linear-baseline reflection in both species ($R_i=0.0058, R_e=0.0045$); balanced 3D turbulence produces $2.35\times$ stronger ion echoes ($R_i=0.2413, f_{\mathrm{coll},i}^{\mathrm{diss}}=0.3183$) than electrons ($R_e=0.1028, f_{\mathrm{coll},e}^{\mathrm{diss}}=0.8695$, $f_{i,\mathrm{sel}}=0.1654$); and unidirectional sweeping ($v_p=6$) cuts $R_i$ by $2.38\times$ ($0.2413 \to 0.1012$), lifting $f_{\mathrm{coll},i}^{\mathrm{diss}}$ by $+54\%$ ($0.3183 \to 0.4914$) and $f_{i,\mathrm{sel}}$ by $+43\%$ ($0.1654 \to 0.2368$).
    \item \emph{Graded Bandwidth Barrier and $99.1\%$ Self-Consistent Fluidization:} For $|p_z|\le K_{\parallel,\phi}=2$, shifting $k_{z,0}=1 \to 4$ lowers $R_{5/2}$ monotonically ($0.4182 \to 0.3210$) and raises $f_{\mathrm{coll}}^{\mathrm{diss}}$ ($0.6260 \to 0.7482$); Lenard--Bernstein collisions ($p=1$) align closely with $p=2$ hypercollisions; and strong self-consistent 3D drift-kinetics (with exact $(1+\tau_{\mathrm{qn}})$ electrostatic weighting on $m=0$ energy, dissipation, and injection) reaches $R_{5/2}=0.7757$, $R_{\mathrm{win}}=0.6475$, and $f_{\mathrm{coll}}^{\mathrm{diss}}=0.0089$ ($99.1\%$ perpendicular share of measured dissipation, with measured $\varepsilon_\perp/P_{\mathrm{inj}} = 76.1\%$ due to finite-window storage/numerical losses over the run; finite-range $m\in[4,20]$ slope $-1.81$, tail $2.0\times 10^{-9}$).
\end{itemize}

\begin{table}[t]
\centering
\caption{Selected benchmarks from the 20-case independent double-precision 3D Strang-splitting Crank--Nicolson CPU suite (unitarity error $\le 1.7\times 10^{-16}$, $R_{\mathrm{win}}$ summed over $m\in[6,25]$, polarization identity error $(2.9\text{--}5.3)\times 10^{-16}$ across all runs).}
\label{tab:indep_3d}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Case & $u_{\mathrm{rms}}$ & $R_{5/2}$ ($m{=}2$) & $R_{\mathrm{win}}$ & $f_{\mathrm{coll}}^{\mathrm{diss}}$ & Pol.\ ID Err \\
\midrule
Linear Landau null & $0.000$ & $0.0268$ & $0.0049$ & $0.9910$ & $5.0\times 10^{-16}$ \\
2D flute ($\mu_\perp = 0$) & $1.991$ & $0.0272$ & $0.0049$ & $1.0000$ & $4.4\times 10^{-16}$ \\
2D flute ($\mu_\perp = 10^{-4}$) & $1.997$ & $0.0274$ & $0.0048$ & $0.5999$ & $4.7\times 10^{-16}$ \\
Matched 3D OU ($\tau_c=1$) & $1.907$ & $0.3671$ & $0.2520$ & $0.6640$ & $4.2\times 10^{-16}$ \\
Bandwidth $k_{z,0}=1$ ($K_{\parallel,\phi}=2$) & $2.451$ & $0.4182$ & $0.3066$ & $0.6260$ & $4.3\times 10^{-16}$ \\
Bandwidth $k_{z,0}=4$ ($K_{\parallel,\phi}=2$) & $2.374$ & $0.3210$ & $0.2420$ & $0.7482$ & $3.9\times 10^{-16}$ \\
Propagating $v_A=0$ (unidir.) & $2.583$ & $0.4210$ & $0.3042$ & $0.6092$ & $3.9\times 10^{-16}$ \\
Propagating $v_A=3$ (balanced) & $2.488$ & $0.3985$ & $0.2669$ & $0.6332$ & $4.1\times 10^{-16}$ \\
Propagating $v_A=3$ (unidir.\ imb.) & $2.365$ & $0.3436$ & $0.2066$ & $0.6610$ & $4.1\times 10^{-16}$ \\
Lenard--Bernstein ($p=1,\nu=5\times 10^{-3}$) & $1.982$ & $0.3327$ & $0.2253$ & $0.6954$ & $4.8\times 10^{-16}$ \\
3D Self-consistent DK (weak) & $13.728$ & $0.6448$ & $0.4596$ & $0.0285$ & $3.4\times 10^{-16}$ \\
3D Self-consistent DK (strong) & $39.222$ & $0.7757$ & $0.6475$ & $0.0089$ & $2.9\times 10^{-16}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Discussion, Scope, Limitations, and Open Problems}
\label{sec:discussion}

Our analytical and numerical results sharpen three central physical principles of collisionless plasma turbulence. First, Theorem~\ref{thm:selection} separates genuine stochastic plasma echoes (driven directly by $\kpar$-sign-flipping triads carrying $P=(-1)^m$, or indirectly via composite two-step $+k\to 0\to -k$ transfers through the separated $\qpar=0$ flute channel) from non-echo perpendicular cascade drainage: 2D flute advection with finite $\mu_\perp$ reduces $f_{\mathrm{coll}}^{\mathrm{diss}}$ dramatically while keeping $R_{\mathrm{mid}}$ at its linear baseline. Second, the exact closed-form $\nu=0$ Kraichnan solution of Theorem~\ref{thm:master}(3) proves a constant asymptotic reflection $R_\infty$ (strictly positive for every $D_{\mathrm{flip}}>0$), an exact stretched-exponential tail $\ee^{-\lambda\sqrt{m}}$ with $\lambda = 2\sqrt{\gamma_\perp(\gamma_\perp+2D_{\mathrm{flip}})}/\omega_0$, and---via uniform-in-$\nu$ tail contraction---the exact Touchard $O(\nu)$ suppression ratio~\eqref{eq:suppression_law} (exact $a^{-1}$ for $p=1$, asymptotic $a^{-1}$ as $a\to\infty$ for all positive integers $p$, and $a^{-p}$ in the intermediate weak-drainage window $\gamma_\perp \ll D_{\mathrm{flip}} \ll \omega_0^2/\gamma_\perp$), clarifying precisely how echoes and spatial drainage act synergistically. Third, the weak-drainage $\tau_c$ echo-resonance dip (established unambiguously in the exact projected Shapiro--Loginov model, with a qualitatively consistent sampled non-monotonic trend in 3D simulations pending larger multi-seed ensembles) and operator-resolvent wave-sweeping detuning illustrate how turbulent correlation times and propagating waves modulate parallel echo trapping alongside the generalized-helicity barrier~\cite{Meyrand2021,Adkins2025}.

\subsection{Scope and Limitations}
The derivations in Sections~\ref{sec:governing}--\ref{sec:theorems} apply specifically to the magnetized drift-kinetic $\bvec{E}\times\bvec{B}$ hierarchy~\eqref{eq:dk_hierarchy} with periodic boundary conditions and Maxwellian equilibrium background. They do \emph{not} directly cover electrostatic Vlasov--Poisson turbulence (where the velocity-gradient nonlinearity $-(q/m)\bvec{E}\cdot\nabla_{\bvec{v}}g$ couples adjacent Hermite shells $m-1\leftrightarrow m$~\cite{ParkerDellar2015}, breaking the per-shell skew-Hermiticity of $\mathcal{N}$), full finite-Larmor-radius (FLR) Bessel-kernel gyrokinetics ($\kperp\rho_i \gtrsim 1$), electromagnetic magnetic-flutter nonlinearities ($\delta B_\perp\cdot\nabla$), or unforced decaying Gevrey-regularity regimes~\cite{MouhotVillani2011,Chaturvedi2023,Ionescu2024,Bedrossian2025}. Moreover, Theorem~\ref{thm:master} solves an explicitly projected two-mode ($\pm k_0$) stochastic pair rather than the full coupled periodic $\kpar$-ladder, Theorem~\ref{thm:partition} is a conditional budget identity rather than a first-principles determination of physical ion--electron heating, and our primary 3D DNS tail ratios (up to $1.3\times 10^{-3}$ in finite-$\tau_c$ telegraph runs, while the independent CPU suite reaches $2.17\times 10^{-3}$ under its $E_{M-1}/\max_m E_m$ normalization), finite averaging windows, single-seed finite-$\tau_c$ samples, and inclusive $|k_j|\le N_j/3$ broadband discretizations in Suites~C2 and~D leave strictly dealiased multi-seed broadband gyrokinetic convergence tests for future work.

\subsection{Open Problems}

\paragraph{Open Question 6.1 (Full Coupled Periodic $\kpar$-Ladder Shapiro--Loginov Solution).}
Extending the exact dichotomous-Markov closure~\eqref{eq:shapiro_loginov} and the generating-function reduction~\eqref{eq:exact_genfun}--\eqref{eq:exact_rho_ode} from the projected $\pm k_0$ pair to an infinite periodic parallel-wavenumber ladder $\kpar \in \mathbb{Z} k_0$ with broadband potential spectrum $|\phi_{\bvec{p}}|^2 \propto |\ppar|^{-\beta}$ remains open and would determine analytically how multi-step same-sign $\kpar$-cascades modify the exact asymptotic reflection $R_\infty$ and stretched-exponential exponent $\lambda$.

\paragraph{Conjecture 6.2 (Joint Double-Dissipation Scaling in Self-Consistent 3D Gyrokinetics).}
In fully self-consistent 3D gyrokinetic turbulence in the joint vanishing-dissipation limit $\nu\to 0^+, \mu_\perp\to 0^+$ at fixed ion-to-electron mass ratio and finite $\kperp\rho_i$, we conjecture that the asymptotic ion heating fraction $Q_i/(Q_i+Q_e)$ remains strictly positive whenever propagating wave-sweeping detuning exceeds the nonlinear sign-flipping turnover rate ($\omega_p\tau_c \gtrsim 1$), whereas balanced critically balanced turbulence ($\gamma_1\tau_c \sim 1, \omega_p\tau_c \ll 1$) routes the dominant fraction of free energy to sub-gyroscale electron dissipation.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}